\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{xcolor,booktabs,microtype,fancyhdr,tikz}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182F44}
\definecolor{teal}{HTML}{00676A}
\definecolor{slate}{HTML}{485F73}
\definecolor{pale}{HTML}{EAF4F3}
\definecolor{rust}{HTML}{934123}
\hypersetup{colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
pdfauthor={Mark Stander},
pdftitle={Failure of the Timelike Tube Theorem Arbitrarily Close to Minkowski Spacetime},
pdfsubject={Free scalar fields, local algebras and recovery at bounded energy}}
\renewcommand{\sectionmark}[1]{}
\newcommand{\running}[1]{\markboth{#1}{}}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\chap}[2]{\section{#2}\running{#1}}
\newcommand{\pagepart}[2]{\subsection{#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\standout}[1]{\par\medskip\noindent #1\par\medskip}
\newtheoremstyle{result}{8pt plus 2pt minus 1pt}{5pt plus 2pt minus 1pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{thm}[prop]{Theorem}
\newtheorem{cor}[prop]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\mathcal H}

\newcommand{\W}{\mathsf W}
\newcommand{\dd}{\mathrm d}
\newcommand{\id}{\mathrm{id}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\one}{\mathbf 1}
\newcommand{\Schat}{\mathfrak S}
\newcommand{\bH}{\mathfrak h}
\newcommand{\cK}{\mathcal K}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ET}{\mathcal E^{T}}
\newcommand{\tube}{\mathcal N}
\newcommand{\Tt}{\operatorname{Tr}}

\newcommand{\test}{C_c^\infty}
\newcommand{\pr}{p_*}
\newcommand{\Hin}{H_{\rm in}}
\DeclareMathOperator{\erf}{erf}
\allowdisplaybreaks[1]
\title{Failure of the Timelike Tube Theorem\\Arbitrarily Close to Minkowski Spacetime}
\author{Mark Stander}
\date{4 January 2027}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begin{center}
  {\LARGE\bfseries\color{ink}\@title\par}
  \medskip
  {\large\@author\par}
  \smallskip
  {\small\href{mailto:mark.stander@gmail.com}{\texttt{mark.stander@gmail.com}}%
  \enspace\textperiodcentered\enspace\@date\par}
  \end{center}}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
Strohmaier and Witten left open whether the timelike tube theorem holds for the free Klein--Gordon field on every smooth globally hyperbolic spacetime. We give a negative answer in four dimensions, even for the metric wave equation. Our counterexamples have Minkowski light cones and an exactly flat laboratory. The tube algebra is strictly smaller than its timelike envelope algebra in every nonzero unital representation. The regions stay fixed while compact conformal perturbations tend to zero in \(C^\infty\). We give a direct proof of the real wave construction used in the argument. For every fixed mass and curvature coupling except the massless conformal case there is such a family. A radiation cosmology admits a variant satisfying the strict dominant energy condition.

A traveller can leave the laboratory, read a bit with certainty and return, even though the complete laboratory statistics leave the bit undetermined. In the incoming vacuum representation, global preparation can encode a system of any finite dimension for exact recovery in an arbitrarily small region of the envelope, with perfect privacy in the tube. Yet exact hiding is unstable under smooth perturbations preserving the flat laboratory. At bounded mean incoming energy one channel per metric recovers all envelope statistics in the flat limit, uniformly even with an entangled reference. This convergence also holds for perturbations that move the light cones. Removing the energy bound first gives maximal error along the counterexamples.
\end{abstract}

\chap{The experiment}{What can a laboratory determine?}\label{sec:intro}

Imagine two observers who meet twice. One stays in a small laboratory. The other travels to a distant site, measures a field there and returns. Suppose the first observer knows the probabilities of every field experiment confined to the laboratory throughout that interval. Could two preparations agree on all those probabilities and still give opposite answers with certainty to the traveller's yes-or-no measurement?

For the free scalar in the Minkowski vacuum representation, the timelike tube theorem rules this out. In the curved spacetimes constructed here it happens. The laboratory lies in an exactly flat half-space. All timelike routes between departure and reunion remain available, and the laboratory clock runs exactly as in Minkowski space. The preparations are compared on the same known spacetime. The traveller could still bring back the answer.

\topic{The statement behind the experiment}
The laboratory sweeps out an open region \(O\). Its timelike envelope \(B=\ET(O)\) consists of the points reached by deforming timelike curve segments in \(O\) through timelike curves with fixed endpoints. The deformation condition matters in general \cite{SWT,Witten}. In our example \(B\) is a double cone. Let \(\A(U)\) denote the von Neumann algebra generated by the local Weyl operators in \(U\). The identity
\begin{equation}\label{eq:tube}
                    \A(O)=\A(B)
\end{equation}
implies that normal states agreeing on \(O\) agree on \(B\). It places no bound on the complexity of synthesising an envelope measurement. Complete laboratory data include correlations across times. We exclude records brought back by a probe that has sampled the exterior field.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.58cm,y=0.48cm,>=stealth,font=\small]
\fill[pale] (0,-4.75)--(4.75,0)--(0,4.75)--(-4.75,0)--cycle;
\draw[slate,dashed,thick] (0,-4.75)--(4.75,0)--(0,4.75)--(-4.75,0)--cycle;
\fill[teal!55](-.25,-4.5)--(0,-4.75)--(.25,-4.5)--(.25,4.5)--(0,4.75)--(-.25,4.5)--cycle;
\draw[slate,->] (-5.35,0)--(5.35,0) node[below right] {\(y+1\)};
\draw[ink,->] (0,-5.15)--(0,5.25) node[above] {\(t\)};
\foreach \s in {.33,.66}{\draw[rust!40,thin,domain=-4:4,samples=60,variable=\t] plot ({2*\s*cos(22.5*\t)},\t);}
\draw[rust,very thick,domain=-4:4,samples=80,variable=\t] plot ({2*cos(22.5*\t)},\t);
\fill[rust] (2,0) circle(2pt);
\fill[ink] (0,-4) circle(1.7pt) (0,4) circle(1.7pt);
\node[teal] at (-1.9,-1.05) {Tube \(O\)};
\draw[teal] (-.88,-1.05)--(-.18,-1.05);
\node[ink] at (-2,1.8) {\(B\)};
\draw[rust,thin] (2.12,.1)--(3.2,1.15)--(5.3,1.15) node[right] {Readout at \(\pr\)};
\draw[slate] (0.12,4)--(5.3,4) node[right] {Reunion};
\draw[slate] (.12,-4)--(5.3,-4) node[right] {Departure};
\draw[rust] (1.45,-2.05)--(3.5,-2.05)--(5.3,-2.05) node[right] {Traveller};
\end{tikzpicture}
\caption{A section through the two worldlines. The traveller's path contracts to the central worldline, with the meetings fixed. The same paths are timelike for every conformal factor used in the counterexamples.}\label{fig:tube}
\end{figure}

\topic{Why the question matters}
Usually we infer a field's future from data spread over space at a single time. Here the available data cover a long time in a small place. A wave that vanishes throughout the laboratory but is present at the traveller's destination defeats this inference. Evolution from a full Cauchy surface remains deterministic.

Following the Minkowski results of Borchers and Araki \cite{Borchers,Araki}, Strohmaier proved a free-field theorem under partial analyticity \cite{St}. Strohmaier and Witten established a theorem under analytic hypotheses for a wider class of fields. They asked whether the free Klein--Gordon result survives on general smooth globally hyperbolic spacetimes and singled out the metric wave operator \cite[Introduction and Theorem 5.3]{SW}. Witten also proposed using an observer's history to describe a region when gravity complicates the independent specification of that region \cite[Sec.~3]{Witten}. Our results concern fields on prescribed spacetimes.

\topic{Results}
Theorem~\ref{thm:metric} proves strict inclusion for a massless minimally coupled field. For any \(s>1\) the conformal factors can be chosen in the Gevrey class \(G^s\). Theorem~\ref{thm:class} treats each fixed pair of mass and curvature coupling, and Theorem~\ref{thm:rad} gives the radiation example. The main classical argument uses a real wave of the type constructed by Liao, L\"u, Zhang and Zheng \cite{Liao}. Appendix~\ref{sec:modes} proves the version used here, including the treatment of the zeros. We combine it with the conformal identity of Liimatainen and Oksanen \cite{LO}.

\topic{How much information can be hidden}
Theorem~\ref{thm:code} gives a quantum code of any prescribed finite dimension. Even superpositions have the same tube state. A reference can be maximally entangled with the encoded system while uncorrelated with the tube. For one qubit the optimal worst-case recovery error with reference is \(3/4\). A Bell test for the original pair succeeds with certainty after local decoding, and with probability \(1/4\) after any channel acting on the tube alone. A separate two-station example puts one qubit in the laboratory itself.

\topic{Energy and stability}
For every positive bound on mean preparation energy there are distinct coherent preparations agreeing on the tube. Their possible discrepancy shrinks in the flat limit. Theorem~\ref{thm:recovery} supplies a single recovery channel at each metric with uniform error tending to zero at fixed energy. Corollary~\ref{cor:limits} shows that the two orders of limits differ. Proposition~\ref{prop:moving} allows moving cones. Section~\ref{sec:unstable} distinguishes stability of fixed laboratory procedures from stability of exact algebra equality.

Appendices~\ref{sec:lower}--\ref{sec:qudit} give a separately reviewable quantitative argument. They distinguish an optimised measurement anywhere in the diamond from measurements on fixed field modes. The qualitative results are independent of these estimates.

\chap{Geometry and waves}{A fixed experiment and a real wave}\label{sec:geometry}
Use signature \((+---)\), \(c=\hbar=1\), \(x=(z,w,y)\), \(e=(0,0,1)\), \(x_c=-e\), \(r=|x-x_c|\), and \(D_a=\{|t|+|x|<a\}\). For every metric take \(R=19/4,\ b=1/4\) and
\begin{equation}\label{eq:geometry}
 B=\{|t|+r<R\},\qquad O=B\cap\{r<b\},\qquad \pr=(0,e).
\end{equation}
The tube has constant radius for \(|t|<9/2\) and tapers to the tips of \(B\). We use \(\pr\) to locate open readout regions. All field measurements below are smeared.

\begin{lem}\label{lem:geom}
For every smooth positive conformal factor \(H\) on Minkowski spacetime,
\(\ET_{H^2\eta}(O)=B\subset D_8\), and \(\pr\in B\setminus\overline O\).
The same holds on any open time slab containing \(D_8\).
\end{lem}
\begin{proof}
The double cone is causally convex. Conversely, for \((t,x)\in B\) choose \(|t|+r<T<R\). Both straight legs from \((-T,x_c)\) through \((t,x)\) to \((T,x_c)\) are timelike. Smooth the velocity on each leg with a profile flat at the meeting point, preserving the integral. The strict speed margin allows the maximum speed to stay below one. Contract the spatial excursion to \(x_c\). For \(\pr\), an explicit family is
\[
 \gamma_\lambda(t)=(t,x_c+2\lambda e\cos(\pi t/8)),\qquad |t|\le4,\quad0\le\lambda\le1,
\]
with speed at most \(\pi/4\). Finally \(|t|+|x|<23/4\) on \(B\). Positive conformal rescaling preserves timelike paths and their deformations.
\end{proof}

\topic{Regularity}
We use the local Roumieu convention. On each compact set \(G^s\) means derivative bounds \(C A^{|\alpha|}(|\alpha|!)^s\). At \(s=1\) this gives real analyticity. For \(s>1\) there are compactly supported \(G^s\) cutoffs equal to one on a prescribed smaller compact set. For instance one can form steps from the zero extension of \(\exp(-x^{-1/(s-1)})\) for \(x>0\). Products and analytic compositions preserve \(G^s\).

\begin{prop}[Classical wave input]\label{prop:wave}
For every \(s>1\) there are real \(2\pi\)-periodic functions \(F,V\) of time and two spatial variables with uniform joint \(G^s\) bounds, satisfying
\[
 (\partial_t^2-\Delta_2+V)F=0,\qquad
 (F,V)=(0,0)\ \text{on }\R\times B_1(0),\qquad
 (F,V)=(1,0)\ \text{off }\R\times K_0
\]
for a compact \(K_0\subset B_2(0)\).
\end{prop}
\begin{proof}
Fix \(s>1\) and one sufficiently large \(M\) in Proposition~\ref{prop:collar}. Proposition~\ref{prop:global} leaves the unit disc unchanged and gives \((F,U)=(1,0)\) for \(\rho\ge R_1\) with \(R_1<2\). Take \(V=U\) and \(K_0=\overline{B_{R_1}(0)}\). The joins preserve the equation and periodicity. Compactness over one period on \(K_0\) gives uniform joint \(G^s\) bounds, since the exterior is constant.
\end{proof}
Only a collar of the first nonzero radius is needed for the metric counterexample. The constant exterior is convenient for writing the scaled equation globally.

\begin{lem}[A fixed tube at a moving scale]\label{lem:scale}
There are \(\delta_n\downarrow0\) and real \(G^s\) functions \(f_n,v_n\) on \(\R^{1+3}\), independent of \(w\), such that
\begin{equation}\label{eq:f}
 (\Box_\eta+v_n)f_n=0,\qquad f_n|_O=0,\qquad f_n(\pr)=1,
\end{equation}
and, with \(C,A\) independent of \(n,\alpha\),
\begin{equation}\label{eq:v}
 \|\partial^\alpha v_n\|_\infty\le C\delta_n^{2+|\alpha|} A^{|\alpha|}(|\alpha|!)^s.
\end{equation}
\end{lem}
\begin{proof}
Let \(R_*=\inf\{|\zeta|: F(t,\zeta)\ne0\text{ for some }t\}\). Then \(1\le R_*<2\) and \(F\) vanishes through radius \(R_*\) by continuity. Choose \(F(t_n,\zeta_n)\ne0\) with \(|\zeta_n|=R_*+\delta_n\downarrow R_*\), put \(\nu_n=\zeta_n/|\zeta_n|\) and take a perpendicular unit vector \(\tau_n\). Set
\[
 L_n(t,z,w,y)=(t_n+\delta_n t,(R_*+\delta_n y)\nu_n+\delta_n z\tau_n),\quad
 f_n=\frac{F\circ L_n}{F(t_n,\zeta_n)},\quad v_n=\delta_n^2 V\circ L_n .
\]
Orthogonality and the common dilation give the equation and the derivative bound after enlarging \(A\). At \(\pr\) the numerator equals the denominator. On \(O\), \(y<-3/4\) and \(y^2+z^2\le25/16\). The squared planar radius minus \(R_*^2\) is therefore at most
\(-3R_*\delta_n/2+25\delta_n^2/16<0\) for all large \(n\). Discarding finitely many indices, the same computation with bound \(-R_*\delta_n/2+100\delta_n^2\) gives
\begin{equation}\label{eq:zeros}
 f_n=0\quad\text{on }D_{10}\cap\{y<-1/4\}.
\end{equation}
The normalising denominator gives no uniform energy estimate.
\end{proof}

\chap{The Weyl algebra}{From continuation to observable algebras}\label{sec:separation}

Let \(P=\Box_g+Q\) on a globally hyperbolic spacetime \((M,g)\) with \(Q\) smooth and real, and set \(E_P=G_{\rm ret}-G_{\rm adv}\). Our retarded solution is supported in the causal future of the source. For real tests \(k,l\) fix
\begin{align}
 \sigma_P(k,l)&=\int_M(E_P k)l\,\dd\vol_g,\label{eq:sigma}\\
 W_P(k)W_P(l)&=e^{-i\sigma_P(k,l)/2}W_P(k+l),\qquad
 W_P(k)^*=W_P(-k),\qquad W_P(Pk)=1.\label{eq:weyl}
\end{align}
All representations are unital on a nonzero Hilbert space. In a representation \(\pi\) define the additive field net by
\begin{equation}\label{eq:net}
 \A_{P,\pi}(U)=\{\pi(W_P(l)):l\in\test(U,\R)\}'' .
\end{equation}
We often suppress \(\pi\). In regular representations \(W_P(l)=\exp(i\Phi_P(l))\). For \(P=\Box_g\) write \(\A_g\).

\begin{prop}[A separating displacement]\label{prop:sep}
Suppose \(Pu=0\) for a real smooth solution with compact Cauchy data, \(u|_O=0\), and \(u\) is nonzero somewhere in an open \(B\supset O\). Then \(\A_{P,\pi}(O)\subsetneq\A_{P,\pi}(B)\) in every representation. There is a group of global Weyl elements \(D_u(a)\) in the tube commutant with
\begin{equation}\label{eq:phase}
 D_u(a)^*W_P(l)D_u(a)=e^{iac_u(l)}W_P(l),\qquad c_u(l)=\int_M ul\,\dd\vol_g .
\end{equation}
\end{prop}
\begin{proof}
Choose a smooth time step \(\rho\) rising from zero to one between two Cauchy surfaces. The support of \(k=P(\rho u)=[P,\rho]u\) is compact by finite propagation from compact data. Uniqueness gives \(G_{\rm ret}k=\rho u,\ G_{\rm adv}k=(\rho-1)u\), so \(E_P k=u\), as in \cite[Theorem 3.4.7]{BGP}. Now \(D_u(a)=W_P(ak)\) gives \eqref{eq:phase} and commutes with every tube generator. Choose \(l\) supported in \(B\) with \(c_u(l)\ne0\) and take \(ac_u(l)=\pi\). Conjugation fixes the tube algebra pointwise and reverses the sign of a represented unitary in \(\A(B)\). Isotony gives strict inclusion. In fact,
\begin{equation}\label{eq:distop}
 \inf_{T\in\A(O)}\|W_P(l)-T\|=1 ,
\end{equation}
since \(2\le\|W_P(l)-T\|+\|-W_P(l)-T\|=2\|W_P(l)-T\|\), with equality for \(T=0\).
\end{proof}
Continuity of \(a\mapsto D_u(a)\) is unnecessary here. The construction places \(D_u(a)\) in the global algebra and makes no assertion about its localisation in \(B\). Equation~\eqref{eq:distop} concerns the operator norm at a fixed metric. Section~\ref{sec:energy} uses a different metric on errors, tested on states of bounded mean energy.

\begin{cor}[Small real external potentials]\label{cor:external}
For every \(m\ge0\), compactly supported real perturbations of the potential \(m^2\), tending to zero smoothly with common compact support, can violate \eqref{eq:tube} on Minkowski spacetime.
\end{cor}
\begin{proof}
Take \(Q_n=m^2+\chi v_n\) with a fixed compact cutoff \(\chi=1\) near \(\overline{D_{10}}\). Since \(f_n\) is independent of \(w\), the function \(e^{mw}f_n\) solves \((\Box_\eta+Q_n)e^{mw}f_n=0\) there. Multiply its two initial data by a spatial cutoff equal to one on the radius-eight ball and supported inside the radius-nine ball. The resulting global solution agrees with it in \(D_8\) by finite propagation \cite[Theorem 3.2.11]{BGP}. Use \eqref{eq:v} and Proposition~\ref{prop:sep}.
\end{proof}

\chap{Metric waves}{Failure for the metric wave operator}\label{sec:metric}
The potential of Lemma~\ref{lem:scale} is an intermediate device. The physical field in Theorem~\ref{thm:metric} obeys the homogeneous metric wave equation.

\begin{lem}[Conformal identity {\cite[Proposition 2.1]{LO}}]\label{lem:conformal}
For any smooth \(h>0\) in four dimensions,
\begin{equation}\label{eq:conformal}
 \Box_{h^2\eta}(f/h)=h^{-3}\left(\Box_\eta f-f\,\frac{\Box_\eta h}{h}\right).
\end{equation}
\end{lem}
\begin{proof}
In the divergence formula \(h^2\partial_b(f/h)=h\partial_b f-f\partial_b h\). Contract with \(\eta^{ab}\), differentiate and divide by \(h^4\). The mixed terms cancel.
\end{proof}

\begin{lem}[Control of the positive solution]\label{lem:positive}
Let \(a(t)=1+\kappa t\), \(0\le\kappa\le1/40\). The real solutions
\[
 (\Box_\eta+v_n)h_n=0,\qquad h_n(0,x)=1,\qquad \partial_t h_n(0,x)=\kappa
\]
satisfy, on \(|t|\le14\),
\begin{equation}\label{eq:hbound}
 \|\partial^\alpha(h_n-a)\|_\infty\le C\delta_n^2 L^{|\alpha|}(|\alpha|!)^s
\end{equation}
for large \(n\), with \(C,L\) independent of \(n,\alpha\). In particular \(h_n>0\) there.
\end{lem}
\begin{proof}
The smooth Cauchy problem can be solved by exhaustion with compact data and uniqueness on dependence cones. Write \(b_n=h_n-a\). Its data vanish and \(\Box_\eta b_n=-v_n(a+b_n)\). The zero-data wave integral for a source \(S\) in three space dimensions is
\[
 (\mathcal I S)(t,x)=\int_0^t\frac{t-\tau}{4\pi}
 \int_{\mathbb S^2} S(\tau,x+(t-\tau)\theta)\,\dd\theta\,\dd\tau .
\]
This holds also for negative \(t\). For spatial orders \(j\le q\), divide the suprema by \(L_0^j(j!)^s\), with \(L_0\ge2A\) in \eqref{eq:v}, and take their maximum. Multiplication by \(v_n\) costs at most \(2C\delta_n^2\) since
\(\sum_{i=0}^j(A/L_0)^i\binom ji^{1-s}\le2\). The wave integral costs at most \(14^2/2\). Absorbing the small multiple of the unknown bounds this norm of \(b_n\) by \(C_1\delta_n^2\) uniformly in \(q\). These estimates may first be taken on truncated dependence cones.

One time derivative of \(\mathcal I\) costs at most one extra spatial derivative of the source. Thus the first two time orders of
\[
 \|\partial_t^j\partial_x^\alpha b_n\|_\infty
 \le C_2\delta_n^2 L_0^{j+|\alpha|}D^j((j+|\alpha|)!)^s
\]
hold after increasing constants. Induct on \(j\) using \(\partial_t^2 b_n=\Delta b_n-v_n(a+b_n)\). The Laplacian costs \(3/D^2\) of the stated bound. The product at total order \(j+|\alpha|-2\) costs at most \(C_3(C_2^{-1}+\delta_n^2)/(L_0D)^2\) by the same grouped binomial sum. Choose \(D\) large, then \(L=L_0D\). Positivity follows from \(a\ge 1-14/40\).
\end{proof}

\begin{thm}[A fixed tube arbitrarily close to flat space]\label{thm:metric}
For every \(s>1\) there are positive \(G^s\) factors \(H_n\) on \(\R^{1+3}\) such that \(g_n=H_n^2\eta\) equals \(\eta\) on \(y\le-1/2\) and off a common compact set, and \(g_n\to\eta\) uniformly with every derivative. Each metric is globally hyperbolic with exactly the Minkowski causal relations. There are real smooth waves with compact Cauchy data satisfying
\begin{equation}\label{eq:strict}
 \Box_{g_n}u_n=0,\qquad u_n|_O=0,\qquad u_n(\pr)=1,\qquad
 \A_{g_n,\pi}(O)\subsetneq\A_{g_n,\pi}(B)
\end{equation}
in every nonzero unital representation \(\pi\).
\end{thm}
\begin{proof}
Use \(\kappa=0\) in Lemma~\ref{lem:positive}. Choose \(G^s\) cutoffs \(0\le\chi,\vartheta\le1\) with \(\chi=1\) on a neighbourhood of \(\overline{D_{10}}\), \(\supp\chi\subset D_{12}\), and \(\vartheta(y)=0\) for \(y\le-1/2\), \(\vartheta(y)=1\) for \(y\ge-1/4\). Set
\begin{equation}\label{eq:patch}
 H_n=a+\chi\vartheta(h_n-a)
\end{equation}
with the product extended by zero off the slab. Here \(a=1\). Positivity, support and convergence follow from \eqref{eq:hbound}. The slices remain Cauchy because causal curves are unchanged.

On \(D_{10}\), put \(\psi_n=f_n/H_n\). For \(y>-1/4\), \(H_n=h_n\) there, so \eqref{eq:conformal} gives \(\Box_{g_n}\psi_n=0\). In the transition region the wave is already zero by \eqref{eq:zeros}. The equation extends to the interface by smoothness. Evolve the data of \(\psi_n\) at zero multiplied by a fixed spatial cutoff equal to one on the radius-eight ball and supported inside the radius-nine ball. The solution agrees with \(\psi_n\) in \(D_8\) in both time directions. Since \(h_n(0,x)=1\), the normalisation is unchanged. Apply Lemma~\ref{lem:geom} and Proposition~\ref{prop:sep}.
\end{proof}

The same displacement proves strictness for \(O_{\rm cyl}=O\cap\{|t|<9/2\}\) in its own timelike envelope. The path in Lemma~\ref{lem:geom} starts from a segment in \(O_{\rm cyl}\). The taper in \eqref{eq:geometry} is useful because its envelope is a double cone.

\subsection{Which scalar fields admit these examples?}
Our curvature sign is \(R_{H^2\eta}=-6H^{-3}\Box_\eta H\). Put \(P_g^{m,\xi}=\Box_g+m^2-\xi R_g\), with \(m\ge0,\ \xi\in\R\). Lemma~\ref{lem:conformal} gives
\begin{equation}\label{eq:VH}
 H^3P_{H^2\eta}^{m,\xi}(f/H)=(\Box_\eta+m^2+V_H)f,\quad
 V_H=m^2(H^2-1)-(1-6\xi)\frac{\Box_\eta H}{H}.
\end{equation}
For two solutions the Cauchy flux weight \(H^2\) cancels the two factors \(H^{-1}\), and derivatives of \(H\) cancel by antisymmetry. The rescaling is symplectic. A physical test \(l\) corresponds to \(H^3l\), which has the same support.

\begin{thm}[Classification within the conformal class]\label{thm:class}
Fix \(m,\xi\) and \(s>1\). Unless \((m,\xi)=(0,1/6)\), the conclusions of Theorem~\ref{thm:metric} hold with the equation and net of \(P_{g_n}^{m,\xi}\). The metrics may depend on \(m,\xi\). For the exceptional pair every smooth positive conformal factor on Minkowski spacetime gives tube equality in the transported Minkowski vacuum representation.
\end{thm}
\begin{proof}
For \(m=0,\xi=1/6\) the potential vanishes identically in \eqref{eq:VH}. The symplectic identification transports each local algebra to the flat one. The envelope is unchanged. Use the flat theorem \cite[Theorem 5.3]{SW}.

For all other pairs take \(F_n=e^{mw}f_n\) as in Corollary~\ref{cor:external}. It has the same zero set and value at \(\pr\) and solves \((\Box_\eta+m^2+v_n)F_n=0\). With \(\beta=1-6\xi\) it remains to realise \(V_h=v_n\) where the wave can be nonzero. If \(\beta=0,\ m>0\), use \(h_n=(1+v_n/m^2)^{1/2}\) for large \(n\). If \(\beta\ne0\), put \(h_n=1+b_1\) and solve with zero perturbation data at \(t=0\),
\begin{equation}\label{eq:cubic}
 \Box_\eta b_1=\beta^{-1}\big[m^2(2b_1+3b_1^2+b_1^3)-v_n(1+b_1)\big].
\end{equation}

For clarity we give the small-data argument on \(|t|\le14\). Define the Banach norm
\[
 |u|_L=\sup_\alpha\frac{\|\partial_x^\alpha u\|_\infty}{L^{|\alpha|}(|\alpha|!)^s},
 \qquad L\ge\max(A,1).
\]
Completeness follows by uniform convergence of derivatives. The product bound is \(|uv|_L\le K_s|u|_L|v|_L\), since
\[
 \sup_j\sum_{i=0}^j\binom ji^{1-s}
 \le 2\sum_{i\ge0}2^{-i(s-1)}=:K_s
\]
by symmetry and \(\binom ji\ge2^i\) for \(i\le j/2\). Use continuous spatial derivatives on the slab and the complete norm \(\sup_t e^{-\mu|t|}|u(t)|_L\). The wave integral has norm at most \(\int_0^\infty re^{-\mu r}\dd r=\mu^{-2}\). On the ball of radius \(e^{-14\mu}\) the unweighted spatial norm is at most one. The right side of \eqref{eq:cubic} has a Lipschitz bound independent of \(\mu\) and large \(n\), placing the weight on the difference. Choose \(\mu\) so the integral map contracts by a factor below \(1/2\), then take \(n\) large enough that its value at zero is smaller than half the radius. The fixed point has \(\sup_t|b_1(t)|_L=O(\delta_n^2)\).

Differentiate the integral once and then use the equation as in Lemma~\ref{lem:positive}. The same product constant applies to the joint weights \(L^{j+|\alpha|}D^j((j+|\alpha|)!)^s\) truncated at a fixed time order. If the bound through order \(j-1\) is \(C_2\delta_n^2\le1\), the right side through \(j-2\) costs \(C_4(1+C_2)\delta_n^2\), independently of \(D\ge1\). The normalised order \(j\) is at most
\([3C_2/D^2+C_4(1+C_2)/(LD)^2]\delta_n^2\). Choose \(C_2\) for the first two orders, then \(D\) large. This proves \eqref{eq:hbound} with \(a=1\).

Patch by \eqref{eq:patch}, multiply \(F_n/H_n\) by \(H_n(\pr)\) to restore the value one, and cut off the Cauchy data as in Theorem~\ref{thm:metric}. The growth in \(w\) only enters on a fixed bounded set.
\end{proof}
The classification is for each fixed coupling. Its estimates need not stay uniform as \(\beta\to0\). The exceptional statement uses conformal flatness.

\subsection{Gravity and a radiation cosmology}\label{sec:grav}
A compact conformal change of Minkowski space has a restrictive gravitational cost. Write \(G_N\) for Newton's constant and \(T=G[g]/(8\pi G_N)\) for the effective source with zero cosmological constant. On a flat affine null line \(x(\lambda)=x_0+\lambda k\) let \(f=H^{-1}\circ x\). For \(g=H^2\eta\), the conformal geodesic law gives affine tangent \(K=f^2k\) and \(\dd\lambda_g=f^{-2}\dd\lambda\). If \(H-1\) has compact spacetime support, the ray is complete. The conformal Ricci formula gives \(\Ric_g(k,k)=2f''/f\), and hence
\[
 \int_{\R}T(K,K)\,\dd\lambda_g
 =\frac{1}{4\pi G_N}\int_{\R} f f''\,\dd\lambda
 =-\frac{1}{4\pi G_N}\int_{\R}(f')^2\,\dd\lambda .
\]
The boundary term vanishes. Every ray on which \(H\) varies has strictly negative averaged null energy, and any nonconstant bump has such a ray. Compare the rigidity theorem in \cite{FH}. This is a constraint on the total source required by Einstein's equation.

\begin{thm}[Perturbations of a radiation cosmology]\label{thm:rad}
On \(M_\kappa=(-1/\kappa,\infty)\times\R^3\) take \(0<\kappa\le1/40,\ a=1+\kappa t\). For each \(s>1\) there are globally hyperbolic \(G^s\) metrics \(g_n\) equal to \(a^2\eta\) on \(y\le-1/2\) and outside \(D_{12}\), converging smoothly to \(a^2\eta\), with the conclusions \eqref{eq:strict}. Their effective sources are conserved and obey the strict dominant energy condition everywhere. The unperturbed minimally coupled massless field has tube equality in the conformally transported Minkowski vacuum.
\end{thm}
\begin{proof}
Use \eqref{eq:patch} with this \(\kappa\). The construction of the wave is local to the fixed slab up to Cauchy evolution, which is well posed on \(M_\kappa\). As \(\Box_\eta a=0\), \eqref{eq:conformal} identifies the unperturbed field with the flat one on a causally convex slab containing a full Minkowski Cauchy surface.

For \(a^2\eta\) the coordinate Ricci tensor is \(\kappa^2a^{-2}\operatorname{diag}(3,1,1,1)\). In the comoving orthonormal frame
\[
 8\pi G_N \rho=3\kappa^2/a^4,\qquad 8\pi G_N p=\kappa^2/a^4 .
\]
For future causal vectors with unit time component the radiation stress on a pair is at least \(\rho-|p|>0\). The normalised directions are compact, the cones are unchanged and this margin is uniform on \(\overline{D_{12}}\). The Einstein tensors converge uniformly there, so the strict inequality persists for large \(n\). The exterior is unchanged. Conservation follows from the contracted Bianchi identity.
\end{proof}

\topic{A local flat limit with strict dominant energy}
One can take \(\kappa_j\downarrow0\) and choose a perturbation at each step satisfying \(\|H_j-a_j\|_{C^{j+2}(\overline{D_{12}})}<\kappa_j^2/j\). Both the strict energy margin and the smallest coordinate Ricci eigenvalue are bounded below by \(c\kappa_j^2\) before perturbation. Their changes are \(o(\kappa_j^2)\). Thus \(\Ric_{g_j}\) remains positive definite as a real quadratic form. The domains exhaust Minkowski spacetime and convergence is smooth on every fixed compact set. For each member the laboratory is in the radiation region and there is a past cosmological boundary.

\topic{Why the source cannot be pure radiation}
Everywhere trace-free total stress with zero cosmological constant forces \(R_g=0\). For \(m=0\), \eqref{eq:VH} then gives \(V_H=(1-6\xi)H^2R_g/6=0\) at all couplings. On these domains the transported vacuum has tube equality. The perturbed source must therefore depart from a radiation fluid somewhere, despite the strict energy inequality.

\topic{A classical source with positive kinetic energy}
The Ricci positivity also permits an explicit, engineered matter action. On a copy of the coordinate domain take the positive target metric \(D_{AB}(X)=\Ric_{AB}(g)(X)/(8\pi G_N)\), fixed as a function of the target variables before variation. For four scalar fields set
\[
 I_X=\tfrac12\int D_{AB}(X)g^{ab}\partial_aX^A\partial_bX^B\,\dd\vol_g,\qquad
 T^X=X^*D-\tfrac12 g\,\tr_g(X^*D).
\]
With \(X^A=x^A\), the trace-reversed Einstein equation \(\Ric_g=8\pi G_N X^*D\) holds. Differentiating gives
\[
 \nabla^a T^X_{ab}=D_{AB}(X)\tau^A(X)\partial_b X^B,\quad
 \tau^A=\Box_g X^A+\Gamma^A_{BC}(D)\partial_a X^B\partial^a X^C .
\]
Bianchi and invertibility of \(D\) and \(\dd X\) give the wave-map equation \(\tau=0\). This inverse construction encodes the desired geometry in the target metric. It gives no dynamical stability result. The main algebraic argument treats the scalar as a test field. Section~\ref{sec:source} considers additional assumptions on its mean stress.

\chap{States and reconstruction}{Hadamard states, finite energy and reconstruction}\label{sec:states}
Fix one compact example in Theorem~\ref{thm:class}, including the minimal case of Theorem~\ref{thm:metric}. Write \(P=P_g^{m,\xi}\) and \(u\) for its separating solution. Choose a constant-time Cauchy surface \(\Sigma_-\) with \(t<-12\). Transport the Minkowski vacuum of mass \(m\) from this flat past by Cauchy evolution. This gives a centred pure quasifree incoming state \(\omega_{\rm in}\), Hadamard globally by propagation \cite[Theorems 5.5 and 5.8]{SV}. This definition requires no identification with an instantaneous vacuum at later times.

Let \(\omega=(-\Delta+m^2)^{1/2}\), \(\Hin=\dd\Gamma(\omega)\) on the incoming Fock space \(\HH\), and let \(q_-,p_-\) be the past data of \(u\). In the one-particle space, using the unitary Fourier transform,
\begin{align}
 h_u&=2^{-1/2}\big(\omega^{1/2}q_-+i\omega^{-1/2}p_-\big),\label{eq:label}\\
 E_u&=\langle h_u,\omega h_u\rangle
 =\frac12\int_{\R^3}(|p_-|^2+|\nabla q_-|^2+m^2|q_-|^2)\,\dd^3x.\label{eq:energy}
\end{align}
The data are smooth and compactly supported. Thus \(0<E_u<\infty\), and \(\|h_u\|<\infty\) also at zero mass since \(|\widehat p_-(p)|^2/|p|\) is locally integrable in three dimensions. Energy here means mean normal-ordered excitation energy in the free past. It need not be conserved during the metric perturbation.

Write \(d_U(\rho,\sigma)=\tfrac12\|\rho|_{\A(U)}-\sigma|_{\A(U)}\|\) in this representation. It is the largest probability difference on an effect \(0\le F\le1\) in \(\A(U)\).

\begin{thm}[Finite-energy indistinguishability]\label{thm:coherent}
There exist pure normal Hadamard states \(\omega_a\), \(a\in\R\), such that
\begin{align}
 \omega_a|_{\A(O)}&=\omega_{\rm in}|_{\A(O)},\label{eq:invisible}\\
 \omega_a|_{\A(B)}&\ne\omega_b|_{\A(B)}\qquad (a\ne b),\label{eq:distinguish}\\
 \omega_a(\Hin)&=a^2 E_u.\label{eq:budget}
\end{align}
For any \(E_*>0\) no rule based only on the tube restriction reconstructs the envelope restriction throughout \(\{\omega_a:a^2E_u\le E_*\}\). For distinct members every state-valued output rule \(\mathcal R\) satisfies
\begin{equation}\label{eq:twopoint}
 \max_{j\in\{a,b\}}d_B\!\left(\mathcal R(\omega_j|_{\A(O)}),\omega_j\right)
 \ge\tfrac12 d_B(\omega_a,\omega_b)>0.
\end{equation}
\end{thm}
\begin{proof}
Use Proposition~\ref{prop:sep} and define \(D(a)=D_u(a)\),
\begin{equation}\label{eq:coherent}
 \omega_a(A)=\langle D(a)\Omega_{\rm in},A D(a)\Omega_{\rm in}\rangle.
\end{equation}
Purity follows by irreducibility. Commutation gives \eqref{eq:invisible}. For \(a\ne b\) take \(l\) supported near \(\pr\) and scale it so \((a-b)c_u(l)\notin2\pi\mathbb Z\). The vacuum characteristic function is a nonzero Gaussian, so
\begin{equation}\label{eq:mean}
 \omega_a(W_P(l))=e^{iac_u(l)}\omega_{\rm in}(W_P(l))
\end{equation}
distinguishes the states. Their two-point functions differ from the incoming one by \(a^2u\otimes u\), a smooth term. In past coordinates \(D(a)\) is a coherent displacement of parameter \(ah_u\), proving \eqref{eq:budget}. Choose \(a=0\) and \(0<|b|\le\sqrt{E_*/E_u}\). A common input has a single output. The triangle inequality gives \eqref{eq:twopoint} for any pair.
\end{proof}

For a real \(l\) as above set \(Q=\Phi_P(l)\), \(c_l=c_u(l)\) and \(\omega_{\rm in}(W_P(tl))=\exp(-t^2s_l^2/2)\). A nonzero symplectic pairing forces \(s_l>0\). The law of \(Q\) in \(\omega_a\) is Gaussian with mean \(ac_l\) and variance \(s_l^2\). Its spectral projections belong to \(\A(B)\) by the one-parameter Weyl group. The half-line beginning at the midpoint of the two means gives
\begin{equation}\label{eq:erf}
 d_B(\omega_a,\omega_b)\ge
 \erf\!\left(\frac{|a-b||c_l|}{2\sqrt2\,s_l}\right)>0\quad(a\ne b).
\end{equation}
For comparison the global overlap is
\begin{equation}\label{eq:overlap}
 |\langle D(a)\Omega_{\rm in},D(b)\Omega_{\rm in}\rangle|
 =\exp\!\left(-\tfrac12(a-b)^2\|h_u\|^2\right).
\end{equation}
Increasing the separation of coherent amplitudes drives the distinguishability towards one at increasing energy. The perfect bit below uses a different preparation.

\begin{cor}[Protocols confined to the tube]\label{cor:protocol}
Every protocol whose induced effects lie in \(\A(O)\) has identical outcome laws in all the states \(\omega_a\). The same holds for independent copies, independently prepared ancillas and adaptive processing whenever the induced effects remain in the corresponding tube algebras.
\end{cor}
\begin{proof}
Each outcome probability is evaluation on an effect. Product restrictions agree, and adjoining an independent ancilla preserves equality. Apply this to each branch, then condition on branches of nonzero probability.
\end{proof}

\subsection{A perfect bit and the limits of separate privacy}
Let \(\Pi\) implement field reversal in the incoming representation and \(\A_{\rm even}\) be the fixed-point algebra of \(X\mapsto\Pi X\Pi\) on the global algebra.

\begin{prop}[Perfect discrimination with equal even statistics]\label{prop:even}
For any sufficiently small neighbourhood \(U\) of \(\pr\) in \(B\), there are two pure finite-energy Hadamard preparations with equal restrictions to \(\A(O)\) and, separately, to \(\A_{\rm even}\). A binary measurement in \(U\) distinguishes them perfectly. The states can nevertheless be distinguished on the algebra generated by these two subalgebras.
\end{prop}
\begin{proof}
Choose \(l\) in \(U\) with \(c_l\ne0\). For \(d>0\) take a nonzero even real \(F\in\test((-d,d))\), \(0\le F\le1\), and \(a c_l>d\). Put
\[
 \Psi_0=\frac{F(Q)\Omega_{\rm in}}{\|F(Q)\Omega_{\rm in}\|},\qquad
 \Psi_\pm=D(\pm a)\Psi_0.
\]
The Gaussian law gives positive filter probability. The two \(Q\)-distributions lie in disjoint intervals about \(\pm a c_l\). The spectral sign reads the bit. The displacements commute with the tube, and \(\Pi\Psi_+=\Psi_-\). Thus both separate restrictions agree. The filter multiplies one oscillator's Gaussian by a smooth compactly supported function. This gives a Schwartz vector, and finite energy and the Hadamard property follow by the finite-mode argument of Lemma~\ref{lem:modes}.

For the last assertion take \(J=\operatorname{sgn}Q\) and an odd self-adjoint unitary \(U_0=\operatorname{sgn}\Phi_P(f)\) in a small central part of the tube spacelike to \(\supp l\), with nonzero field mode. Neither quadrature has a zero eigenspace. These signs commute. The observables \(U_0\) and \(U_0J\) commute as well, the second is even, and multiplying their outcomes gives \(J\). In fact every bounded odd \(X\) equals \(U_0(U_0X)\) with \(U_0X\) even. Decomposition into even and odd parts shows that \(\A_{\rm even}\) and this one tube unitary generate the full global algebra.
\end{proof}
With a parity-preserving prescription the two preparations have equal renormalised stress expectations. The joint test uses a particular nonlocal even observable. No identification of that observable with a stress measurement is assumed. The filter is a heralded operation. Both it and the displacement can be represented in bounded early regions by moving their test representatives with the equation of motion. The energy bound concerns the prepared field, excluding the work required for the filter and the apparatus.

\chap{Exact quantum codes}{An exact quantum code in the envelope}\label{sec:codes}
Identical restrictions of a family of states alone say little about superpositions. Privacy of a subspace also requires control of all off-diagonal matrix elements of the tube algebra. We combine the displacement of Proposition~\ref{prop:sep} with the quantum one-time pad \cite{Mosca} and use the language of private and correctable algebras \cite{Crann}.

Fix one example of Theorem~\ref{thm:class}. Put \(\tube=\A(O)\). Take any open neighbourhood \(U\subset B\) of \(\pr\) disjoint from \(O\), as small as desired, and let \(M_U=\A(U)\). The encoder may prepare the entire field. Decoding uses \(M_U\) alone.

\begin{thm}[Exact privacy and local recovery]\label{thm:code}
For each \(d\ge2\) there are an isometry \(J:\C^d\to\HH\), a normal state \(\tau\) of \(\tube\) and a unital \(*\)-homomorphism \(\iota:M_d(\C)\to M_U\) satisfying
\begin{equation}\label{eq:code}
 J^*TJ=\tau(T)1_d\quad(T\in\tube),\qquad \iota(X)J=JX\quad(X\in M_d(\C)).
\end{equation}
All code unit vectors define pure global Hadamard states. Their mean past energies have a common finite bound depending on the metric, \(U\) and \(d\). Privacy and recovery persist for inputs entangled with a reference.
\end{thm}

\subsection{Local oscillator coordinates}
At \(t=0\) the canonical momentum is \(H^2\partial_t\Phi\). Smearing field and momentum by the same real \(L^2\)-normalised compact smooth \(b_0\) gives a pair \(Q_{b_0},P_{b_0}\) with \([Q_{b_0},P_{b_0}]=i\). Both one-parameter Weyl groups belong to the algebra of every open neighbourhood of \(\{0\}\times\supp b_0\). Their Cauchy labels are supported there, and the time step in Proposition~\ref{prop:sep} can be made arbitrarily thin. Writing \(p_u=H(0,\cdot)^2\partial_tu(0,\cdot)\) gives the group identities
\begin{equation}\label{eq:shift}
 D(a)^*Q_{b_0}D(a)=Q_{b_0}+a\int u(0,x)b_0(x)\,\dd^3x,\quad
 D(a)^*P_{b_0}D(a)=P_{b_0}+a\int p_u(x)b_0(x)\,\dd^3x.
\end{equation}
Disjoint spatial supports give symplectically orthogonal pairs.

Choose two disjoint small balls on this slice inside \(U\). In the first choose a pair \(Q,P\) for which the coefficient \(c=\int u(0,x)b_0(x)\,\dd^3x\ne0\), possible since \(u(\pr)=1\). In the second choose a normalised smearing orthogonal to \(u(0,\cdot)\) and \(p_u\) there. Two real constraints leave infinitely many choices. Call the second oscillator \(Y\). The displacement translates \(Q\) by \(ac\) and commutes with the \(Y\) algebra. Finally choose a flag oscillator \(Z\) in a small region far enough away to be spacelike to \(B\) and to the compact support of the implementing test \(k\). It commutes with both \(\A(B)\) and \(D(a)\).

\begin{lem}[Finite sets of oscillators]\label{lem:modes}
The indicated oscillator algebras act as full operator algebras on separate \(L^2(\R)\) factors with multiplicity. Prescribe Schwartz wavefunctions in those coordinates and a fixed Schwartz vector in remaining active coordinates, keeping all other modes in vacuum. The resulting vectors, their displacements and finite linear combinations have finite mean past energy and, upon normalisation, define Hadamard states.
\end{lem}
\begin{proof}
Take the finite complex span \(L\) of the past one-particle vectors of the pairs and the displacement. Its bosonic Fock space factors off from that of \(L^\perp\). Complete the specified pairs to a real symplectic basis in \(L\). The finite-dimensional Schr\"odinger representation and metaplectic coordinate changes give the tensor factors \cite{Folland}. Fourier transforms, linear coordinate changes, quadratic phases and Weyl translations preserve Schwartz space.

Schwartz vectors have finite number moments. Every vector of \(L\) has finite one-particle energy. The restriction of the energy \emph{form} to \(L\) is bounded, so the second-quantised expectation on the indicated vectors is bounded by a constant times mean particle number. Invariance of \(L\) under \(\omega\) is unnecessary.

Each mode has a smooth spacetime wavefunction. Compact smooth past data give rapid decay at large momentum and a locally integrable singularity at worst \(|p|^{-1}\) in the massless field wavefunction. The integrability persists after differentiation, and smooth Cauchy evolution propagates smoothness. The change in two-point function is a finite sum of products of these smooth functions and their conjugates. This proves the Hadamard assertion also for normalised superpositions.
\end{proof}

\subsection{The encoding and its verification}
\begin{proof}[Proof of Theorem~\ref{thm:code}]
Let \(N=d^2\) and let \(U_j\) be the products of powers of the cyclic shift and the phase \(|b\rangle\mapsto e^{2\pi ib/d}|b\rangle\). Averaging over phases removes off-diagonal entries and averaging over shifts equalises the diagonal. Thus
\begin{equation}\label{eq:twirl}
 \frac1N\sum_{j=1}^N U_j^* X U_j=\frac{\Tt X}{d}\,1_d .
\end{equation}

Identify \(Y\)'s oscillator factor with \(\C^d\otimes\ell^2(\N_0)\) by grouping consecutive Hermite functions into blocks of \(d\). Let \(L_Y(X)=X\otimes1\) and embed the input in the first block via an isometry \(S:\C^d\to\HH\). Hold every other coordinate fixed as in Lemma~\ref{lem:modes}, choosing a smooth \(Q\) wavefunction supported in a bounded interval \(I\) and the zeroth Hermite vector on \(Z\). Use \(a_j\) such that \(I+a_jc\) are disjoint, set \(D_j=D(a_j)\), and let \(V_j\) swap the zeroth and \(j\)-th Hermite vectors on \(Z\). Put
\begin{equation}\label{eq:J}
 J_j=V_jD_jSU_j,\qquad J=N^{-1/2}\sum_{j=1}^N J_j .
\end{equation}
Different branches lie in orthogonal flag sectors whose projections commute with every \(T\in\tube\). Hence \(J_i^*TJ_j=0\) for \(i\ne j\). As \(V_j,D_j\) commute with \(T\),
\begin{equation}\label{eq:private}
 J^*TJ=\frac1N\sum_{j=1}^N U_j^*S^*TSU_j=\frac{\Tt(S^*TS)}d\,1_d .
\end{equation}
Taking \(T=1\) gives isometry. The scalar is a normal state of the tube.

For recovery partition the real line into \(N\) Borel sets containing the respective intervals \(I+a_jc\). Their spectral projections \(P_j\) for \(Q\) satisfy \(P_i J_j=\delta_{ij}J_j\). They commute with the \(Y\) algebra and both belong to \(M_U\). Consequently
\begin{equation}\label{eq:decoder}
 \iota(X)=\sum_j P_j L_Y(U_j X U_j^*)
\end{equation}
is a unital \(*\)-homomorphism. As \(D_j,V_j\) commute with \(L_Y\) and \(L_Y(X)S=SX\), it satisfies \(\iota(X)J_j=J_jX\) branch by branch. Both identities in \eqref{eq:code} tensor with a reference identity. The joint tube--reference state is the product of \(\tau\) and the reference marginal. Lemma~\ref{lem:modes} applies to the finite sum. The positive energy form has a finite matrix on the code and hence a finite maximum on its unit sphere.
\end{proof}
A mixed encoding can omit the remote flag and use the uniform mixture of the \(D_j SU_j\) branches. The decoder needs no access to the flag in either case. We do not assume that \(\iota(M_d)\subset\tube'\) or that preparation can be confined to \(U\).

\begin{cor}[Exact error with a reference]\label{cor:error}
For this code the least worst-case error of a channel recovering the logical state from the tube, tested jointly with an arbitrary finite reference, is \(1-d^{-2}\). The same holds for recovery of the entire envelope state. Error is half the norm of the difference of the joint states.
\end{cor}
\begin{proof}
A maximally entangled input gives the product \(\tau\otimes1_d/d\) on tube and reference. Any channel on the tube alone yields a logical output \(\sigma\otimes1_d/d\). Projection onto the original maximally entangled vector has probability \(d^{-2}\) there and one on the target. An envelope recovery would also recover the logical state by \eqref{eq:decoder}. Conversely, ignore the tube and return the maximally mixed logical state. On a joint input this is the uniform twirl on the logical system. The identity branch has weight \(d^{-2}\). Convexity bounds the error by \(1-d^{-2}\). Encoding this output by \(J\) and restricting to \(B\) cannot increase the error.
\end{proof}

\begin{cor}[Perfect discrimination and worst-case recovery]\label{cor:many}
A countable family of pure finite-energy Hadamard states agrees on \(\tube\) and is perfectly distinguishable by one spectral measurement in \(U\). Without a common energy cap every state-valued recovery rule has worst-case distance one on this family.
\end{cor}
\begin{proof}
Translate a fixed Schwartz state with compact \(Q\) support to countably many disjoint intervals by \(D(a)\). The orthogonal interval projections have probabilities tending to zero in any common proposed output, since their finite sums are at most one. Each projection has probability one in its own target.
\end{proof}

\subsection{A Bell experiment with one mode in the laboratory}
\begin{cor}[Entanglement undecidable from the tube]\label{cor:bell}
There are commuting qubit algebras in spacelike separated small regions, one inside \(O\) and one inside \(U\), and two finite-energy Hadamard preparations with identical tube states. On these qubits one preparation is a Bell state and the other is a product of maximally mixed marginals.
\end{cor}
\begin{proof}
Shrink the readout region if needed. Use a further oscillator near \((0,x_c)\), spacelike to the readout, for a qubit \(A\). Run \eqref{eq:J} for \(d=2\) leaving \(A\) free. The embedding \(S\) now takes qubits \(A,L\), and the twirl acts on \(L\) alone. The displacement commutes with \(A\), so for \(T\in\tube\),
\[
 J^*TJ=\left(\tfrac12\Tt_L(S^*TS)\right)\otimes1_L .
\]
The tube sees only the input marginal on \(A\). The physical \(A\) and the decoded observables reproduce the two-qubit input. Compare \((|00\rangle+|11\rangle)/\sqrt2\) with \(1_A/2\otimes1_L/2\). The standard CHSH settings \(Z,X\) and \((Z\pm X)/\sqrt2\) give \(2\sqrt2\) and zero respectively. Finite mixtures preserve finite energy and the Hadamard property.
\end{proof}
The product assertion concerns just the chosen matrix algebras. The second station is outside the tube.

\chap{Energy and recovery}{What survives at fixed energy?}\label{sec:energy}
For fixed \(m,\xi\) identify the theories by data on one common early flat slice. Let \(\A_n\) denote the resulting nets, \(\A_0\) the Minkowski vacuum net and \(\Hin\) the common past Hamiltonian. For normal global states put
\[
 d_{n,U}(\rho,\sigma)=\sup_{\substack{F\in\A_n(U)\\0\le F\le1}}|\rho(F)-\sigma(F)|,\quad
 \mathcal C_E=\{\rho\text{ normal state on }\mathcal B(\HH):\rho(\Hin)\le E\}.
\]
The optimum equal-prior success probability in a binary test is \((1+d_{n,U})/2\).

\subsection{One channel for all measurements and references}
In the Heisenberg picture a recovery channel is a normal unital completely positive map \(\mathcal R:\A_n(B)\to\A_n(O)\). A tube state \(\sigma\) predicts the envelope state \(\sigma\circ\mathcal R\). With \(\jmath_n\) the inclusion of \(\A_n(B)\) into \(\mathcal B(\HH)\), set
\begin{equation}\label{eq:error}
 \epsilon_n(E)=\tfrac12\inf_{\mathcal R}
 \sup_{\substack{k\ge1,\ \rho\ {\rm normal\ state\ on}\ \mathcal B(\HH\otimes\C^k)\\
                 \rho(\Hin\otimes 1_k)\le E}}
 \big\|\rho\circ[(\jmath_n-\mathcal R)\otimes\id_k]\big\| .
\end{equation}
The norm is on functionals of \(\A_n(B)\otimes M_k\). Only the field carries an energy constraint. The order of quantifiers requires one channel for all states, reference dimensions and measurements at a given accuracy.

\begin{thm}[Uniform recovery in the flat limit]\label{thm:recovery}
For the fixed regions \eqref{eq:geometry} and any fixed \(m,\xi\), let \(g_n=H_n^2\eta\) with \(H_n>0\) smooth, \(H_n-1\) supported in a common compact set and \(H_n\to1\) smoothly. For every finite \(E\ge0\),
\begin{equation}\label{eq:flatlimit}
 \lim_{n\to\infty}\epsilon_n(E)=0 .
\end{equation}
For each accuracy and energy, all sufficiently large \(n\) admit such channels factoring through a matrix algebra of size bounded independently of \(n\).
\end{thm}
This result is independent of Proposition~\ref{prop:wave}. We first use energy nuclearity to reduce all reference-assisted tests to a finite list of normal functionals. We then pass between the moving algebras and the flat net.

\begin{lem}[Energy compression with a reference]\label{lem:nuclear}
For a bounded double cone \(C\), put \(\mathcal L=\A_0(C)\), \(P_L=\one_{[0,L]}(\Hin)\). There are normal functionals \(\tau_j\in\mathcal L_*\) and bounded \(B_j\) on \(P_L\HH\) with
\begin{equation}\label{eq:nuclear}
 P_L XP_L=\sum_{j\ge1}\tau_j(X)B_j,\quad X\in\mathcal L,\qquad
 \sum_j\|\tau_j\|\|B_j\|<\infty .
\end{equation}
Consequently if \(D:\mathcal M\to\mathcal L\) is the difference of two normal unital completely positive maps, all joint states of \eqref{eq:error} obey
\begin{equation}\label{eq:tail}
 \|\rho\circ(D\otimes\id_k)\|\le4\sqrt{E/L}+\sum_j\|\tau_j\circ D\|\,\|B_j\|,\qquad L>0.
\end{equation}
\end{lem}
\begin{proof}
For the free scalar in three space dimensions condition \(N_\sharp\) gives a nuclear restriction map from trace class on \(P_L\HH\) to the local predual. Use \cite[Eqs.~(2), (14), (18), (19) and Theorem 3.7]{Dym} for \(m=0\) and \cite[Theorem 3.1 and Appendix B]{Dyp} for \(m>0\), at \(p=1\). Their local functionals are normal. Restoring a multiple of the vacuum adds only a rank-one term, and a slightly larger cutoff covers the endpoint. Translations commute with the energy. Dualising the absolutely summable expansion gives \eqref{eq:nuclear}.

Set \(P=P_L\otimes1_k\). Markov's inequality gives \(\rho(1-P)\le E/L\). Factoring the density matrix through its square root yields \(\|\rho-P\rho P\|_1\le2\sqrt{E/L}\). The amplified difference has norm at most two. Apply \eqref{eq:nuclear} to the image of a matrix contraction \([X_{ab}]\). Its compression is
\[
 \sum_j B_j\otimes[(\tau_j\circ D)(X_{ab})].
\]
For a scalar functional \(\ell\), \(\|[\ell(X_{ab})]\|\le\|\ell\|\) by compressing between two scalar unit vectors in \(\C^k\). Absolute summability gives \eqref{eq:tail} independently of \(k\).
\end{proof}

\begin{lem}[Localisation of weak limits]\label{lem:wot}
There is a fixed bounded double cone \(C\) with \(\A_n(B)\subset\A_0(C)\) for all \(n\), including zero. Every weak operator subsequential limit of contractions \(F_n\in\A_n(B)\) belongs to \(\A_0(B)\). For fixed \(l\) the represented \(W_n(l)\) and their adjoints converge strongly to \(W_0(l)\) and its adjoint.
\end{lem}
\begin{proof}
Choose \(t_-\) strictly before all perturbations and \(B\). For \(l\) supported in \(B\), the early data of the causal solution \(E_n l\) have support in a common compact spatial ball by finite propagation and the common cones. They specify the represented Weyl operator in the flat net. A double cone \(C\) with base at \(t_-\) containing that closed ball in its interior works by the time cutoff argument. We may enlarge \(C\) to contain \(B\).

For any fixed test, \eqref{eq:VH} gives the exact Green-operator relation
\[
 H_n E_n l=E_{\Box_\eta+m^2+V_{H_n}}(H_n^3l).
\]
The rescaled retarded or advanced solution minus its flat counterpart satisfies the perturbed equation with source \((H_n^3-1)l-V_{H_n}G_0 l\) for the corresponding flat Green operator \(G_0\), with zero data beyond the source in the relevant direction. On the fixed slab needed to compute the data, the source tends to zero with every derivative on a common compact spatial support. Differentiated wave energy estimates and Sobolev embedding give smooth convergence of the data. At \(t_-\) all metric factors are flat. Compact support gives convergence in \eqref{eq:label}, including at zero momentum. Strong continuity of the Fock Weyl operators gives the claim.

For every test \(l\) in the open spacelike complement \(B'\), locality gives \([F_n,W_n(l)]=0\). Strong convergence with adjoints passes this identity to a bounded weak limit \(F\). Vacuum double-cone duality \cite[Theorem 4.8]{Cam} gives \(F\in\A_0(B')'=\A_0(B)\).
\end{proof}

\begin{lem}[Simultaneous approximation]\label{lem:simul}
Use \(C\) of Lemma~\ref{lem:wot}, \(\mathcal L=\A_0(C)\). For each finite list \(\tau_1,\ldots,\tau_q\in\mathcal L_*\) and \(\epsilon>0\) there are normal unital completely positive maps \(\mathcal R_n:\A_n(B)\to\A_n(O)\) for all sufficiently large \(n\) with
\[
 \max_{j\le q}\|\tau_j\circ(\jmath_n-\mathcal R_n)\|<\epsilon.
\]
They factor through a common finite matrix algebra.
\end{lem}
\begin{proof}
\emph{Step 1. Move the flat algebra inside itself.}
For \(m=0\) let \(\alpha_\lambda\) be conjugation by the unitary dilation about \((0,x_c)\), \(0<\lambda<1\). It maps \(\A_0(B)\) onto \(\A_0(B_\lambda)\), with \(B_\lambda\) the concentric cone of radius \(\lambda R\). At the spatial origin the one-particle dilation is \(f(p)\mapsto\lambda^{3/2}f(\lambda p)\) on \(L^2(\R^3,\dd^3p)\). In \eqref{eq:label} the data at the central time scale to \(\lambda^{-1}q(x/\lambda),\lambda^{-2}p_0(x/\lambda)\), where \(p_0\) denotes the momentum datum. Translate the centre, second quantise and use the time-slice description.

For \(m>0\) use the local canonical isomorphism of Eckmann and Fr\"ohlich \cite[Secs.~3--5, in particular Theorems 4.4 and 5.1]{EF}. The map constructed there identifies equal-time field and momentum Weyls with the same test data on the bounded base. Consequently its implementing unitary identifies all the concentric sub-ball algebras at once. This compatibility is essential. Transport the massless dilation unitaries by that fixed unitary. No massive dilation symmetry is used.

In both cases the implementing unitaries tend strongly to one as \(\lambda\uparrow1\). Extend the finitely many functionals normally to \(\mathcal B(\HH)\) by the trace-class description of the concrete predual. Finite-rank approximation gives trace-norm continuity of the conjugate functionals. Choose \(\lambda\) sufficiently close to one that
\[
 \sup_{X\in\A_0(B),\ \|X\|\le1}|\tau_j(X-\alpha_\lambda(X))|<\epsilon/4\qquad(j\le q).
\]

\emph{Step 2. Factor through a matrix algebra.}
The split property \cite[Introduction and Theorem 5.6]{Split}, transported by the same canonical identification for \(m>0\), gives a type I factor
\(\A_0(B_\lambda)\subset\mathcal F\subset\A_0(B)\).
In a decomposition \(\HH=K_1\otimes K_2\) with \(\mathcal F=\mathcal B(K_1)\otimes1\), slicing the second factor in a normal state gives a normal unital completely positive projection \(E_{\mathcal F}:\mathcal B(\HH)\to\mathcal F\). The composition \(E_{\mathcal F}\alpha_\lambda\) agrees with \(\alpha_\lambda\) on \(\A_0(B)\). For finite-rank projections \(P_N\uparrow1\) of rank \(N\) on \(K_1\) use the unital approximation
\[
 Y\longmapsto P_NYP_N+\omega_N(P_NYP_N)(1-P_N),
\]
with \(\omega_N\) a state of the matrix corner. The error on a trace-class representative \(D\) of a normal functional on \(\mathcal F\) is bounded by
\(\|D-P_NDP_N\|_1+|\Tt D(1-P_N)|\to0\).
Thus there are normal unital completely positive maps
\[
 \mathcal B(\HH)\xrightarrow{\ a\ } M_N \xrightarrow{\ b\ } \A_0(B)=\A_0(O)
\]
with \(\|(\tau_j\circ(\id-ba))|_{\A_0(B)}\|<\epsilon/2\) for all \(j\). The equality is the flat tube theorem \cite[Theorem 5.3]{SW}.

\emph{Step 3. Move the domain.}
For all large \(n\) the same functional bounds with \(3\epsilon/4\) hold on the unit balls of \(\A_n(B)\). Otherwise take a violating sequence with fixed \(j\). Separability gives a weakly convergent subsequence of contractions. Its limit is in the flat unit ball by Lemma~\ref{lem:wot}. The normal functional \(\tau_j\circ(\id-ba)\) on \(\mathcal L\) is weak operator continuous on bounded sets by trace-class approximation, contradicting the flat bound.

\emph{Step 4. Move the range without losing complete positivity.}
The Choi matrix \(C_b=[b(e_{ij})]\) is positive. Conversely a positive block matrix \([Y_{ij}]\) defines a completely positive map \(e_{ij}\mapsto Y_{ij}\) by writing \(Y_{ij}=\sum_l A_{li}^*A_{lj}\), and unitality means \(\sum_iY_{ii}=1\) \cite{Choi}. By Kaplansky density and norm approximation, approximate \(C_b^{1/2}\) strongly together with its adjoint by uniformly bounded matrices \(Z\) of polynomials in flat Weyls smeared in \(O\). For \(\delta>0\) set
\[
 Y=Z^*Z+\delta I,\qquad S=\sum_i Y_{ii},\qquad
 \widetilde Y_{ij}=S^{-1/2}Y_{ij}S^{-1/2}.
\]
The new blocks give a unital completely positive map since \(S\ge N\delta I\). At fixed \(\delta\) they converge strongly to \((b(e_{ij})+\delta\delta_{ij}I)/(1+N\delta)\). Choose \(\delta\) small and then one polynomial matrix so the new map approximates \(b\) against all \(\tau_j\) in functional norm on \(M_N\) within \(\epsilon/8\). Only finitely many entries are involved.

Replace the flat Weyls by the \(n\)-th Weyls with the same tests and repeat the normalisation. Strong convergence with adjoints and continuous functional calculus on a common bounded interval away from zero for \(S\) give convergence of the new blocks to the chosen approximants. The resulting maps \(b_n:M_N\to\A_n(O)\) satisfy \(\|\tau_j\circ(b_n-b)\|<\epsilon/4\) for large \(n\). Now \(\mathcal R_n=b_n a|_{\A_n(B)}\) works by contractivity of \(a\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recovery}]
In \eqref{eq:tail} first take \(L\) large. Then take \(q\) so \(2\sum_{j>q}\|\tau_j\|\|B_j\|\) is small. This controls the tail uniformly for \(D=\jmath_n-\mathcal R_n\) since both maps are contractions. Lemma~\ref{lem:simul} makes the finite part as small as desired with a common matrix size for all large \(n\). All estimates are uniform in the joint state and \(k\).
\end{proof}

\subsection{The operational meaning of the two limits}
For individual effects put
\[
 e_n(E)=\sup_{\substack{F\in\A_n(B)\\0\le F\le1}}
 \inf_{\substack{T\in\A_n(O)\\0\le T\le1}}\ \sup_{\rho\in\mathcal C_E}|\rho(F-T)|.
\]
Using \(T=\mathcal R_n(F)\) gives \(e_n(E)\le\epsilon_n(E)\). Using the same \(T\) for two preparations then yields
\begin{equation}\label{eq:operational}
 0\le\sup_{\rho,\sigma\in\mathcal C_E}\big[d_{n,B}(\rho,\sigma)-d_{n,O}(\rho,\sigma)\big]
 \le2e_n(E)\le2\epsilon_n(E)\longrightarrow0 .
\end{equation}
One channel preserves positivity and normalisation of all the simulated outcomes simultaneously.

\begin{cor}[Two orders of limits]\label{cor:limits}
For the counterexamples of Theorem~\ref{thm:class}, \(\epsilon_n(E)>0\) for every \(n\) and every \(E>0\). Moreover,
\begin{equation}\label{eq:limits}
 \lim_{n\to\infty}\lim_{E\to\infty}\epsilon_n(E)=1,\qquad
 \lim_{E\to\infty}\lim_{n\to\infty}\epsilon_n(E)=0 .
\end{equation}
For each fixed \(\gamma\in(0,1]\), the infimum of mean energy budgets allowing two states with identical tube restrictions and envelope distance at least \(\gamma\) tends to infinity.
\end{cor}
\begin{proof}
Theorem~\ref{thm:coherent} gives positivity for \(k=1\). At fixed \(n\) choose any \(q\) members of Corollary~\ref{cor:many} and take \(E\) above their mean energies. A channel assigns their common input a single state. At least one of the \(q\) orthogonal readout projections then has probability at most \(1/q\) against target probability one. Thus \(1-1/q\le\epsilon_n(E)\le1\). Theorem~\ref{thm:recovery} gives the second limit. Use \eqref{eq:operational} and monotonicity in \(E\) for the last claim.
\end{proof}

\begin{cor}[Imperfect quantum codes]\label{cor:imperfect}
Encode one half of a maximally entangled pair of dimension \(d\) into the field by any channel. Let the resulting normal joint state \(\rho\) have mean field energy at most \(E\). Let \(\ell\) be the distance of its tube--reference state from \(\rho_O\otimes1_d/d\), with \(\rho_O\) the tube marginal. If an envelope decoder fails the test for the original maximally entangled state with probability \(p_{\rm fail}\), then
\begin{equation}\label{eq:imperfect}
 \ell+p_{\rm fail}+\epsilon_n(E)\ge1-d^{-2}.
\end{equation}
\end{cor}
\begin{proof}
Apply a near-optimal recovery and then the decoder. The success probability differs from \(1-p_{\rm fail}\) by at most \(\epsilon_n(E)\) plus an arbitrarily small tolerance. Replacing the actual tube--reference state by the product changes it by at most \(\ell\). On the product the success probability is \(1/d^2\) for any decoded output. Let the tolerance go to zero.
\end{proof}
A qubit with fixed preparation budget along any sequence of Theorem~\ref{thm:recovery} therefore obeys \(\liminf_n(\ell_n+p_{{\rm fail},n})\ge3/4\).

\subsection{When the light cones move}\label{sec:moving}
\begin{prop}[Varying principal part]\label{prop:moving}
Let smooth time-oriented metrics \(g_n\) on \(\R^4\) agree with Minkowski outside a common compact spacetime set and converge smoothly to it, with the same time orientation in the past. Use a fixed mass and coupling and the common incoming representation. For the tapered \(O\), put \(B_n=\ET_{g_n}(O)\). The conclusion of Theorem~\ref{thm:recovery}, including a common matrix size at each fixed accuracy and energy, holds with \(B_n\) as target. It also holds with the fixed coordinate region \(B\).
\end{prop}
\begin{proof}
For large \(n\) the coordinate \(t\) is temporal and every future causal curve has coordinate speed at most \(1+\eta_n\), \(\eta_n>0,\ \eta_n\to0\), by uniform cone comparison. An inextendible causal curve cannot end at finite coordinate time, since the speed bound would give a limiting point allowing extension. Thus the time slices are Cauchy.

For a timelike path with endpoints \((t_\pm,x_\pm)\in O\), the bounds \(|x_\pm-x_c|<R-|t_\pm|\) and the speed bound imply
\[
 r(t)\le\min\{R+t+2R\eta_n,R-t+2R\eta_n\}.
\]
It follows that \(O\subset B_n\subset\{|t|+r<R+3R\eta_n\}\). A lower approximation of \(B_n\) by smaller cones is unnecessary.

All early data of sources in \(B_n\) have support in a common compact spatial ball, so the represented target algebras lie in one bounded flat double-cone algebra. For a fixed smooth test compare the two Green solutions using the perturbed operator on their difference. Its source is the difference of the two operators applied to a fixed smooth flat solution, tending to zero with every derivative on the required compact slab. Uniform hyperbolicity gives the differentiated energy estimates with uniform constants. One can commute spatial derivatives and bound the commutator terms by Gronwall, eliminating second time derivatives via the equation. Compact support gives convergence of early one-particle data and strong convergence of Weyls and adjoints.

Every compact subset of \(B'\) has positive separation margin \(r-|t|-R\). It is spacelike to \(B_n\) for large \(n\) by the same speed bound. Every weak limit of target contractions therefore commutes with the flat complementary Weyls. Flat Haag duality puts it in \(\A_0(B)\). These are exactly the inputs to Lemma~\ref{lem:simul}, whose polynomials use only fixed tests in \(O\). Lemma~\ref{lem:nuclear} on the common early algebra then proves the assertion. The fixed-target case uses the same inclusions.
\end{proof}
This proposition gives qualitative recovery for changing principal parts. The conformal classification in Theorem~\ref{thm:class} concerns a different question, namely exact equality at each metric.

\chap{Stability and readout}{What can destroy exact hiding?}\label{sec:unstable}

Two questions about stability have different answers. One can repeat a fixed smooth experiment after a small change of geometry. One can also optimise over the entire algebra anew at each metric. We keep the incoming preparations fixed in both comparisons.

\subsection{A calibrated probe and a fixed set of experiments}
In the coherent pair \(D(\pm a)\Omega_{\rm in}\) choose \(l\) near \(\pr\) as in \eqref{eq:erf}. Couple a qubit initially in \((|0\rangle+|1\rangle)/\sqrt2\) by
\[
 |0\rangle\langle0|\otimes1+|1\rangle\langle1|\otimes W_P(\lambda l).
\]
Its two possible off-diagonal entries are half the Gaussian characteristic functions, up to complex conjugation. Their difference lies along one Pauli axis. The best equal-prior decision on the outgoing qubit succeeds with probability
\begin{equation}\label{eq:probe}
 P_\lambda=\tfrac12\left[1+e^{-\lambda^2 s_l^2/2}\,|\sin(\lambda a c_l)|\right].
\end{equation}
This ideal gate assumes control of a spacetime smearing and a phase reference. A time-ordered linear coupling to a conserved qubit projector adds a calibratable phase because the field commutator is scalar. For related rapid probe models see \cite{Probe}.

For \(z=|ac_l|/s_l>0\) and \(x=|\lambda ac_l|\), the first sine lobe dominates all later ones at equal sine magnitude. Differentiation gives the unique optimum \(x\tan x=z^2\) in \(0<x<\pi/2\). The choice \(x=\pi/2\) instead gives the simple sufficient budget
\[
 P_\lambda=\tfrac12(1+e^{-E_{\rm det}/E}),\qquad
 E=a^2 E_u,\qquad E_{\rm det}=\frac{\pi^2s_l^2 E_u}{8c_l^2}.
\]
The two energy scales concern field preparation. They omit the work of building and operating the device. Every tube-only protocol has success \(1/2\) for the original pair.

\begin{prop}[Fixed apparatus]\label{prop:device}
Fix opposite coherent data in the common free past, a finite circuit of controlled Weyl gates with finite-dimensional ancillas, and its smooth spacetime tests. For positive conformal factors agreeing with one outside a common compact set, uniformly bounded in \(C^2\) and bounded away from zero, a change \(\eta_0=\|\widetilde H-H\|_{C^2}\) changes the reduced state of the ancillas in trace distance by \(O(\eta_0)\). For a pair initially agreeing in the tube, any such fixed tube circuit has advantage \(O(\eta_0)\), while a fixed positive readout advantage persists for sufficiently small changes.
\end{prop}
\begin{proof}
The potential in \eqref{eq:VH} changes by \(O(\eta_0)\). In rescaled coordinates the difference of the mean fields solves the new equation with zero past data and source \(-(\widetilde V-V)\) times the old mean. The \(H^1\oplus L^2\) energy estimate and Gronwall give the asserted order for means, including the change of \(H^3l\). Propagate the advanced solution of that source test to the free slice for the variance. The same estimate, now with both source and potential changes, controls the difference of the mode data. On a common compact support this controls the one-particle norm even at \(m=0\) by bounding the Fourier supremum by the spatial \(L^1\) norm. It also controls the symplectic phases. Reduce each word in the finitely many output entries by \eqref{eq:weyl} to one phase times one Weyl operator. Finite dimensionality gives the trace distance claim.
\end{proof}

\subsection{Exact equality is dense among these conformal factors}
We recall a useful description of the one-particle spaces. For a region \(U\), let \(\cK_g(U)\) be the closed real span in the incoming one-particle space of the labels of its real test sources. The symplectic form is \(2\operatorname{Im}\langle\cdot,\cdot\rangle\) with the inner product linear in its second entry. By the Green pairing, \(y\in\cK_g(U)^\sigma\) precisely if the corresponding solution vanishes on \(U\) as a distribution. Indeed the pairing with a test is the smeared solution by \eqref{eq:sigma} on smooth compact data. The test-to-label map is continuous in the test topology, so this extends by density and gives distributional solutions. Double symplectic complementation recovers any closed real subspace, since the form is represented by an invertible complex structure. Equality of the closed label spaces implies equality of the von Neumann algebras by strong Weyl continuity.

\begin{thm}[Restoring tube equality]\label{thm:dense}
Let \(s>1\) and let \(H>0\) be \(G^s\), with \(H=1\) on \(y\le-1/2\) and \(\supp(H-1)\subset D_{12}\) compact. There are \(H_j\to H\) smoothly with the same constraints and cones, for which \(\A_j(O)=\A_j(B)\) in the incoming representation. If a fixed pair of incoming normal states has \(d_O=0,\ d_B=1\) at \(H\), then \(d_{j,O}\to1\), without changing the incoming energies.
\end{thm}
\begin{proof}
Choose a \(G^s\) cutoff \(\chi\) supported inside \(D_{12}\) and equal to one near \(\overline B\cup\supp(H-1)\). For a Gaussian approximate identity \(G_j\) on the time line set
\[
 H_j=1+\chi\big(G_j*_t(H-1)\big).
\]
Time convolution preserves the half-space condition and the cutoff gives the support condition. All derivatives converge uniformly. The factors are positive for large \(j\) and have joint Gevrey bounds by differentiating \(H-1\) under the integral. Near \(B\) the time dependence is analytic with uniform local bounds on compact spatial sets. The reciprocal is locally analytic there as well.

Apply \cite[Definition 3.1 and Theorem 3.2]{St} to the rescaled equation on the open spacetime \(B\). The principal part is flat and the potential is locally analytic in time. The envelope in that theorem contains all of \(B\) by the contracted timelike paths of Lemma~\ref{lem:geom}. Every distributional solution zero on \(O\) therefore vanishes in \(B\). Equality of the symplectic complements gives equality of the two label spaces, hence equality of the algebras. The cutoff outside this spacetime need not be analytic.

Use the same incoming coordinates for all metrics. The argument of Lemma~\ref{lem:wot} for differences of Green solutions works also with the fixed smooth limiting \(H\) in place of 1. Thus the Weyls for fixed tests converge strongly with their adjoints. Approximate a limiting diamond effect strongly on bounded sets by self-adjoint Weyl polynomials followed by continuous clipping into \([0,1]\), using Kaplansky density. Each fixed clipped expression transfers to the approximating diamond and converges strongly there, since the polynomial norm is bounded by the sum of absolute coefficients. Normality gives \(\liminf_j d_{j,B}\ge d_B\). Use \(d_{j,O}=d_{j,B}\le1\).
\end{proof}
For the pair of Proposition~\ref{prop:even}, the best tube success can thus jump from \(1/2\) to arbitrarily close to one. Proposition~\ref{prop:device} explains why no single fixed finite circuit witnesses that jump. The metric limit here is a fixed counterexample. In Theorem~\ref{thm:recovery} the limit is Minkowski space.

\subsection{A sufficient angular regularity condition}\label{sec:ang}
In the rescaled equation write \(\Box=\Box_\eta\) and let \(\Pi_k\) project onto spherical harmonics of degree \(k\) about \(x_c\). The following argument uses no time analyticity.

\begin{prop}[Exponential angular decay]\label{prop:angular}
Consider \((\Box+m^2+V)w=0\) with \(V\) real, smooth and compactly supported. For some \(0<a<b\), suppose on \(a\le r<R,\ |t|<R-r\),
\[
 \sup_{t,r}\|\Pi_kV(t,r,\cdot)\|_\infty\le C e^{-\nu k}\qquad(\nu>0).
\]
Then \(\A_V(O)=\A_V(B)\) in the incoming representation. This includes arbitrary smooth time-dependent radial potentials and finite angular expansions in this class.
\end{prop}
\begin{proof}
Let \(w\) be a solution from the one-particle symplectic complement of the tube. It is locally \(L^2\). Indeed, localise its incoming data on a large ball covering the needed domains of dependence. At high momentum they lie in \(H^{1/2}\oplus H^{-1/2}\) by \eqref{eq:label}, and the low multiplier \(|p|^{-1/2}\) gives smooth local data by Cauchy--Schwarz. The free wave formula and Gronwall with a smooth compact potential propagate this regularity on fixed slabs.

Take \(a<R'<R\), \(z=rw\), and let \(Z_\ell(r)\) be the \(L^2\) norm of \(\Pi_\ell z\) on the sphere and \(|t|<R'-r\). Let \(F_\ell\) be the analogous norm for \(\Pi_\ell(Vz)\). The projected wave equation, read with \(r\) as evolution variable, is
\[
 (\partial_r^2-\partial_t^2)\Pi_\ell z
 =[\ell(\ell+1)/r^2+m^2]\Pi_\ell z+\Pi_\ell(Vz).
\]
Both data vanish near \(r=a\) in this triangle. The one-dimensional wave formula gives
\[
 Z_\ell(r)\le\int_a^r(r-s)\big[\lambda_\ell^2Z_\ell(s)+F_\ell(s)\big]\,\dd s,\qquad
 \lambda_\ell=C_0(\ell+1),
\]
where \(\lambda_\ell^2\ge\ell(\ell+1)/a^2+m^2\). Translating the smaller time interval by at most \(r-s\) stays inside the larger one. For rough waves convolve locally in time on smaller triangles, convolving the whole prescribed source. The remaining coefficient depends only on \(r\), and the smoothed equation gives radial regularity. Pass to the limit in local \(L^2\). Iteration for fixed \(\ell\) sums the positive kernel to \(\sinh(\lambda_\ell(r-s))/\lambda_\ell\). The factorial remainder tends to zero by integrability.

Start at \(a_0=a\), or any radius up to which all modes already vanish. Multiply by \(d_\ell(r)=e^{-\lambda_\ell(r-a_0)}\). On a step of length \(h<\nu/(2C_0)\) we have
\[
 \|(d_\ell Z_\ell)(r)\|_{\ell^2}\le
 C\int_{a_0}^r\|(d_\ell F_\ell)(s)\|_{\ell^2}\,\dd s
 \le C'\int_{a_0}^r\|(d_\ell Z_\ell)(s)\|_{\ell^2}\,\dd s .
\]
Indeed multiplication by a degree \(k\) block links only degrees differing by at most \(k\), by polynomial degree and duality. Each block norm is at most \(Ce^{-\nu k}\). Conjugating by the weights costs at most \(e^{C_0hk}\). Summing \((2k+1)Ce^{-\nu k/2}\) bounds row and column sums. Gronwall gives zero on the step. Iterate finitely many times, take \(R'\uparrow R\), then use double complementation.
\end{proof}

\subsection{An interaction that returns a signal}
The construction uses linear field evolution. For one test of its dependence on linearity, keep the same two incoming coherent means and take the massless minimally coupled example. Let \(h\) be a smooth switch of compact support after preparation. Consider the classical equation
\[
 P_g\varphi+\frac{\lambda}{3!}h\varphi^3=0,\qquad P_g=\Box_g .
\]
\begin{prop}[First-order leakage for a specified encoding]\label{prop:interaction}
For any nonzero \(a\), there is a nonnegative \(h\) supported arbitrarily near \(\pr\) and a real \(f\) supported in the later tube for which the two solutions with past values \(\pm au\) have different readings at first order in \(\lambda\).
\end{prop}
\begin{proof}
Differentiating the retarded solution at zero gives
\[
 \left.\partial_\lambda\right|_0\int f(\varphi_+-\varphi_-)\,\dd\vol_g
 =-\frac{a^3}{3}\int h\,u^3 G_{\rm adv}f\,\dd\vol_g .
\]
On a fixed slab the differentiated solution follows by Duhamel iteration in a high Sobolev norm, where the cubic and its derivatives are bounded on bounded sets.

The advanced kernel at \(\pr\) has a nonzero light-cone term at the future null intersection \((2,x_c)\in O\). To see this directly, use \eqref{eq:VH}. The free massless retarded kernel in three space dimensions is the positive measure \(\delta(t-|x|)/(4\pi|x|)\). Its spacetime convolution with itself is \(\one_{t>|x|}/(8\pi)\), as follows by radial and polar integration about the direction \(x\). Thus the first correction with bounded potential has a bounded kernel on a finite slab. Each further convolution costs at most the time integral with weight \(t-\tau\) in the supremum norm, giving a convergent series by the factorial bound for iterates. Time reversal gives the advanced statement. The positive conformal weights cannot remove the light-cone term. Choose \(f\) near the intersection so \(G_{\rm adv}f(\pr)\ne0\). Then \(u^3G_{\rm adv}f\) is smooth with fixed nonzero sign near \(\pr\), and a nonnegative bump \(h\) there gives a nonzero integral.
\end{proof}
For the formal first retarded quantum correction with the cubic Wick ordered in the incoming Gaussian state, the two expectations of the Wick cube are \((\pm au)^3\). The same coefficient of \(a^3\) follows. A change of local Wick prescription can change lower powers \cite{FR,HW}. For a switch confined to the region where \(u=0\), the unmodified classical waves solve the switched equation exactly. These calculations test one encoding and one interaction mechanism. They leave the algebraic tube problem for interacting fields open.

\clearpage
\chap{Source assumptions}{Two conditional statements about backreaction}\label{sec:source}
The main results compare test fields on a fixed geometry. This section asks two narrower questions about the source, with zero cosmological constant. We restrict to the free, massless, minimally coupled field. The first calculation allows the physical size of the experiment to increase. The second keeps it fixed.

\subsection{The same mean stress for two signs}
The construction of Section~\ref{sec:grav} extends to an additional smooth conserved symmetric tensor \(S\). In four dimensions put
\[
 \bar S=S-\tfrac12g\,\tr_g S,\qquad
 D=\Ric_g/(8\pi G_N)-\bar S .
\]
When \(D>0\) as a real quadratic form, freeze this positive matrix as a function of the target variables. The same identity map solves the wave-map and Einstein equations with the additional source \(S\), since \(\nabla^a S_{ab}=0\) and trace reversal in four dimensions is involutive.

Choose one radiation example with positive definite Ricci tensor from Section~\ref{sec:grav}. Work on \(I\times\R^3\), where \(I\) contains \([-14,14]\) and its compact closure lies strictly inside the radiation domain. All data extend slightly past its ends. There is a uniform positive lower bound on the coordinate Ricci eigenvalues, by compactness on the patch and spatial homogeneity outside. Before the deformation the rescaled field \(H u\) obeys the flat equation. Use its transported vacuum and the two signs of Proposition~\ref{prop:even}. The same construction applies with an early slice between the past boundary and the patch.

\begin{prop}[An engineered source on a finite slab]\label{prop:semiclass}
Fix a conserved local Hadamard stress prescription with the cosmological and Einstein terms absorbed in the gravitational couplings and fixed curvature-squared counterterms. For sufficiently large constant \(L\) the scaled metric \(g_L=L^2g\) admits one positive target metric and one identity map \(X\) for which
\[
 G[g_L]=8\pi G_N\big(T^X[g_L]+\langle T[g_L]\rangle_\pm\big)
\]
holds on the slab for both preparations, in free evolution before a probe is coupled. The target may depend on \(L\) and on the common quantum stress.
\end{prop}
\begin{proof}
Identify the scaled field in the same coordinates by \(\Phi_L=L^{-1}\Phi\). The two-point function scales by \(L^{-2}\) and the canonical flux is unchanged. The test \(l_L=L^{-3}l\) preserves the smeared field, and scaling the separating solution by \(L^{-1}\) preserves the shift. Both signs therefore keep their readout and tube properties and have the same mean stress \(S_L\) by parity.

In fixed covariant coordinate components \(S_L=O(L^{-2}(1+|\log L|))\). In four massless dimensions the world function scales by \(L^2\), the van Vleck coefficient is unchanged, and the coefficient of the Hadamard logarithm scales by \(L^{-2}\). Subtracting the scaled parametrix introduces at most a local logarithmic term. Covariant derivatives add no power in these coordinates, a metric trace is paired with \(g_L\), and the fixed curvature-squared stress terms scale as \(L^{-2}\) \cite{HW,HWR}. The bound is uniform on the slab. The vacuum contribution is homogeneous sufficiently far from the patch by finite propagation. The finite-mode corrections have bounded profiles and derivatives there, by integrable Fourier amplitudes of smooth compact free data propagated on a finite slab. On the remaining compact region use smoothness.

Trace reversal preserves the bound. The coordinate Ricci tensor is unchanged by constant scaling. Thus \(D_L=\Ric_g/(8\pi G_N)-\bar S_L>0\) for large \(L\). The preceding conserved-source construction gives the claim.
\end{proof}
\topic{Scope of the construction} The source is chosen using the common expectation. Stress fluctuations and stability of the coupled evolution remain open. No specified ordinary fluid or apparatus has been shown to produce this geometry.

\subsection{A constraint at fixed physical size}
Let \(g=H^2\eta\) in dimensionless coordinates and take \(L^2g\) as the physical metric. Write \(\pm v\) for opposite coherent means and \(\phi=Lv\). Use \(B_0=\{t=0,\ r<R\}\), Euclidean coordinate tensor norms and \(\ell_P=\sqrt{G_N}\) in our units.

\begin{prop}[A local bound for coherent signals]\label{prop:fixedsize}
Assume \(v|_O=0\). Suppose the trace-reversed equation on \(B_0\) reads
\[
 \Ric_g/(8\pi G_N)=\dd v\otimes\dd v+D+\bar S_0,\qquad D\ge0
\]
where \(S_0\) is the stress common to the pair before displacement and the additional trace-reversed source \(D\) is nonnegative as a matrix. Put \(K=\|\Ric_g-8\pi G_N\bar S_0\|_{L^\infty(B_0)}\). Then
\[
 d_B(\omega_+,\omega_-)\le\min\{1,C(L/\ell_P)\sqrt K\}.
\]
The constant is uniform for a fixed free comparison slice, uniform \(C^2\) bounds and a positive lower bound on \(H\) on the required finite domain, with the corresponding free incoming vacuum for the rescaled field.
\end{prop}
\begin{proof}
The matrix inequality bounds each first derivative of \(\phi\) at zero time by \(C L\sqrt{K/G_N}\). Since \(\phi\) is zero in the central ball, integration along line segments gives the same order bound on its value. Thus the \(H^1\oplus L^2\) norm of the data of \(H\phi\) on \(B_0\) has this bound. Extend the first datum by bounded reflection in a collar followed by cutoff and the second by zero. The resulting finite-energy wave agrees on the diamond by finite propagation. It produces the same displaced restrictions because their means agree there. Propagate its data to the free slice. Compact support and the finite-time energy estimate control the one-particle norm \(\|z\|\) as in Proposition~\ref{prop:device}. By \eqref{eq:overlap} the global opposite coherent distance is \(\sqrt{1-e^{-4\|z\|^2}}\le2\|z\|\). Restriction decreases this distance.
\end{proof}
This conclusion requires the stated matrix order. A bound on curvature alone does not control cancellations against other sources. The proposition concerns coherent displacements, so it leaves the filtered perfect bit and general encodings outside its scope.

For a compact perturbation in the potential class of Appendix~\ref{sec:lower}, the extended data in the proof have dimensionless past energy at most \(C L^2K/G_N\). Both extended solutions agree with their originals throughout \(B\), so tube equality and the readout distance are unchanged. If the quantitative estimate in Corollary~\ref{cor:cost} holds, a fixed gap \(\gamma>0\) then requires
\[
 (L/\ell_P)\sqrt K\ \ge\ c\,\gamma\,\sqrt{\log(1/\|V_H\|_\infty)}
\]
for sufficiently small nonzero potential. This last consequence alone uses the proposed rate. The extended pair is a comparison for the field equation and carries no assumption about the gravitational equation outside the base.

\clearpage
\chap{Discussion}{Discussion}\label{sec:discussion}
A round trip is a statement about causal curves. Inferring the statistics at the destination is a statement about the solutions of the field equation and the algebra they generate. The distinction survives when the cones agree exactly and the initial value problem is well posed. The time-slice property still holds. Reeh--Schlieder cyclicity concerns vectors generated by local operations on a chosen state. It does not identify two algebras or make restriction of all states injective.

An observer can know the metric, the equation and the full tube state and still fail to distinguish the encoded alternatives. Even an exactly flat half-space need not carry the Minkowski vacuum statistics, because waves leaving it can be affected by the exterior before returning. A record brought back by the traveller changes the accessible algebra. The construction permits no superluminal communication and loses no global information.

Table~\ref{tab:scope} distinguishes the choices of metric, preparation and measurement.
\begin{table}[htbp]
\centering
\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.28\linewidth}p{.47\linewidth}p{.17\linewidth}@{}}
\toprule
\textbf{What is fixed} & \textbf{Conclusion} & \textbf{Result}\\
\midrule
A counterexample, the site \(\pr\) and a finite code dimension & A global encoding has exact tube privacy and a decoder arbitrarily near the site. Its energy bound depends on the choices. & Theorem~\ref{thm:code}\\
A mean energy bound as the metric tends to flat space & One recovery channel controls every joint test with a reference, uniformly over preparations. & Theorem~\ref{thm:recovery}, Prop.~\ref{prop:moving}\\
A finite probe circuit and the past data & Small smooth changes of the metric give small changes of the recorded probabilities. & Prop.~\ref{prop:device}\\
A perfectly hidden pair, with the readout allowed to vary & Along suitable nearby metrics, the best tube-only success probability approaches one. & Theorem~\ref{thm:dense}\\
Physical size and a positive additional source after trace reversal & For coherent means the local residual tensor in the Einstein equation bounds the possible signal. & Prop.~\ref{prop:fixedsize}\\
\bottomrule
\end{tabular}
\caption{The order of optimisation matters. Energy refers to the incoming field unless the physical size is specified.}\label{tab:scope}
\end{table}

Corollary~\ref{cor:limits} is an example of noncommuting limits. If the energy constraint is removed first, the orthogonal alternatives at a single metric control the error. If the metric is first taken to flat space, uniform recovery at each finite budget controls it instead.

The quantitative analysis below concerns a more specific optimisation. A potential budget permits one to choose a metric and a measurement anywhere in the diamond. The proposed matching construction moves the measurement towards the boundary and increases its spatial resolution. For a fixed finite collection of smooth modes with independent flat labels the lower bound is stronger. An important intermediate problem remains open here. What energy is required if the observer may use \emph{all} measurements in a fixed small open region around \(\pr\) whose closure stays inside \(B\)?

The channels are algebraic. Their implementation cost and bandwidth, the work of global preparation and the dynamics of gravity during that preparation are separate questions. The radiation example retains a past cosmological boundary.

\par\medskip\noindent{\small\textbf{Methodology and AI assistance.}
OpenAI's ChatGPT and Codex assisted with proof development and checking, literature searches, editing and \LaTeX{} preparation. Python (SymPy, NumPy, SciPy) was used to check the wave residual, Bessel estimates and finite-dimensional identities. These checks do not constitute formal verification.\par}

\appendix
\clearpage
\numberwithin{equation}{section}

% Appendix A. Direct classical argument.
\chap{Classical wave construction}{Real waves with a tunable outer frequency}\label{sec:modes}

We give a proof of Proposition~\ref{prop:wave} based on the annular construction of Liao, L\"u, Zhang and Zheng \cite{Liao}. The essential issue is to obtain a real smooth potential even at the zeros of a real oscillating wave. We first construct the solution near the boundary of its zero region, keeping that radius fixed and varying an integer frequency \(M\). We then join the last mode to the exterior value one. Write \(\rho,\theta\) for polar coordinates in the plane and \(\mathcal L=\partial_t^2-\Delta_2\). Constants in the collar estimates may depend on the fixed parameters \(h,p,s,\sigma\).
\begin{prop}[Uniform collar]\label{prop:collar}
Fix \(s>1\) and a small constant \(0<h<1/10\). For all sufficiently large integers \(M\) there is a real \(2\pi\)-periodic wave \(F_M\) with potential \(U_M\) on \(\rho\le\rho_0+\eta\), \(\rho_0=1+h\), \(\eta>0\) fixed. Both vanish for \(\rho\le1\). They solve \((\partial_t^2-\Delta_2+U_M)F_M=0\). Near \(\rho_0\) the potential vanishes and
\[
 F_M=A_0(\rho)\cos(\lambda_0t+m_0\theta),\qquad A_0(\rho_0)=1,\qquad
 c M\le A'_0/A_0\le C M .
\]
The potential extends by zero beyond the collar with
\(\|\partial^k U_M\|_\infty\le C e^{-cM} C_1^k(k!)^s\).
Below any fixed \(\rho_0-\eta'>1\) the wave and its first derivatives are exponentially small in \(M\), with constants depending on \(\eta'\). Each wave is \(G^s\).
\end{prop}
\noindent\textit{Proof of Proposition~\ref{prop:collar}.}
Take \(1<\sigma<s\), \(p>3\) integral with \(\sigma+3/(p-3)<s\), \(b_0=1.08,\ q=b_0^{-2/p}\), \(n_j=q^{-j/2}\). For \(j\ge0\) put
\[
 \rho_j=1+h q^j,\quad d_j=\rho_j-\rho_{j+1},\quad
 \lambda_j=\lceil M n_j^p\rceil,\quad m_j=\lceil\lambda_j(\rho_j+3d_j)\rceil,\quad
 L_j=M n_j^{p-3}.
\]
Take \(c_j>0\) and modes \(A_j=c_jJ_{m_j}(\lambda_j\rho)\), \(f_j=A_j\cos(\lambda_j t+m_j\theta)\). The Bessel equation makes each mode a free wave. On \(I_j=[\rho_{j+1},\rho_j]\) and for \(i=j,j+1\), put \(P_i=\rho A_i'/A_i,\ D_i=(m_i^2-\lambda_i^2\rho^2)^{1/2}\). Then
\[
 D_i\asymp M n_j^{p-1},\qquad D_i<P_i<1.03D_i .
\]
The turning radii of the two modes are \(\rho_j+3d_j\) and \(\rho_j+(3q-1)d_j\) up to rounding by at most \(1/\lambda_i\). Since \(d_j=h(1-q)n_j^{-2}\), this proves the size estimate and leaves a fixed multiple of \(d_j\) to spare. For the slope bounds use
\[
 \rho P_i'=D_i^2-P_i^2,\quad
 P_i=m_i-\lambda_i^2\rho^2/(2m_i+2)+O(\rho^4)\quad(\rho\downarrow0).
\]
The expansion starts above \(D_i\) and below \(1.03D_i\). At lower contact \(P_i'=0>D_i'\). At an upper contact with \(a=1.03\),
\[
 \rho(P_i-aD_i)'=-(a^2-1)D_i^2+a\lambda_i^2\rho^2/D_i<0 ,
\]
since \(D_i^3/(\lambda_i^2\rho^2)\gtrsim M n_j^{p-3}=L_j\) up to and a fixed fraction of \(d_j\) beyond \(\rho_j\). The ratio \(D_i^3/(\lambda_i^2\rho^2)\) decreases with \(\rho\) there. Thus neither first contact can occur. An intervening amplitude zero would contradict boundedness of the logarithmic derivative on compact positive radial intervals.

\topic{Matching the modes}
For \(x=(\rho_j-\rho)/d_j\) the ratio of squared \(D\)'s satisfies
\[
 \frac{D_{j+1}^2}{D_j^2}
 \le b_0^2\frac{3q-1+x}{3+x}+O(M^{-1})
 \le 0.8748+O(M^{-1}) .
\]
In factoring each difference of squares, the ratio of the two sum factors is at most one before rounding. Rounding relative to \(d_j\) costs \(O((Mn_j^{p-2})^{-1})\) uniformly. Both turning radii exceed \(\rho_j\) by a fixed fraction of \(d_j\). Since \(1.03\sqrt{0.875}<1\), for large \(M\) the logarithmic derivative of \(A_j/A_{j+1}\) is at least \(c M n_j^{p-1}\).

Match the two amplitudes at each midpoint, recursively from \(A_0(\rho_0)=1\). On the inner and outer quarters respectively the weaker amplitude divided by the stronger one is at most \(e^{-c L_j}\). Also \(A_{j+1}(\rho_{j+1})\le e^{-c L_j}A_j(\rho_j)\). As \(L_j/L_{j-1}\) is fixed, both amplitudes on \(I_j,\ j\ge1\), are at most \(C e^{-c' L_j}\). On \(I_0\) the corresponding bound holds away from the top endpoint by monotonicity and the slope bounds.
\topic{A real correction}
Let \(\chi\) be a \(G^\sigma\) step rising from 0 to 1 between \(1/16\) and \(3/16\), and put \(u=(\rho-\rho_{j+1})/d_j\). Start with \(v=\chi(u)f_j+\chi(1-u)f_{j+1}\). Where the cutoffs are constant use \(F=v,\ U=0\). On either transition let \(A\) and \(\psi\) be the dominant amplitude and phase. Write
\[
 X=\cos\psi,\quad Y=\sin\psi,\quad h_1=v/A=X+b_1,\quad
 p_1=\dd v/A,\quad E=\mathcal L v/A,\quad P=Q(p_1,p_1)
\]
where \(\mathcal L=\partial_t^2-\Delta_2\) and \(Q\) is the inverse metric pairing with diagonal \(1,-1,-\rho^{-2}\). Write the weak mode as \(A_w\cos\psi_w\) with cutoff \(\zeta\). Then
\[
 b_1=\zeta(A_w/A)\cos\psi_w,\qquad
 E=-\frac{2\zeta' A_w'+(\zeta''+\rho^{-1}\zeta')A_w}{A}\cos\psi_w .
\]
The components of \(p_1\) are affine in \(X,Y\). In the following polynomial operation keep the weak mode, amplitudes and their derivatives in the coefficient ring.

Reduce \(P=P_0(X)+Y P_1(X)\) using \(Y^2=1-X^2\). Put \(C=P_0(-b_1),\ D=P_1(-b_1)\). Without the weak mode, \(C=-D_{\rm dom}^2/\rho^2,\ D=0\). Errors are polynomial in \(M,n_j\) times \(e^{-cL_j}\). Thus \(\Delta=C^2-D^2(1-b_1^2)\) stays separated from zero. Set
\[
 \alpha=-E(C-DY)/(2\Delta),\qquad E+2\alpha P=h_1 B_1 .
\]
For the second expression, multiply the left side by \(\Delta\) and reduce by \(Y^2=1-X^2\). The two coefficients of \(1,Y\) become
\[
 E[\Delta-C P_0(X)+D(1-X^2)P_1(X)],\qquad -E[C P_1(X)-D P_0(X)].
\]
Both vanish at \(X=-b_1\). Divide each by the monic polynomial \(X+b_1\) and then by the separated denominator \(\Delta\). This defines \(B_1\) everywhere on the transition, including at a wave zero.

\topic{The potential}
Set \(g_1=\alpha h_1\), \(F=v e^{g_1}\) and
\[
 U=-B_1-2Q(p_1,\dd\alpha-\alpha\,\dd\log A)-\mathcal Lg_1-Q(\dd g_1,\dd g_1).
\]
Using \(\dd g_1=\alpha p_1+h_1(\dd\alpha-\alpha\dd\log A)\) in
\[
 A^{-1}e^{-g_1}\mathcal L(v e^{g_1})
 =E+2Q(p_1,\dd g_1)+h_1[\mathcal L g_1+Q(\dd g_1,\dd g_1)]
\]
gives exactly \(-h_1 U\), so the equation holds identically. On constant-cutoff patches the correction is zero. Adjacent formulas match on open intervals.
\clearpage
\topic{Uniform joint Gevrey estimates}
A zero of \(J_m(\lambda z)\) at \(0<|z|<m/\lambda\) would yield a regular Dirichlet radial eigenfunction \(J_m(\lambda z r)\) on \(0<r<1\). Integration with weight \(r\) against its conjugate gives a real eigenvalue \(\lambda^2z^2\ge m^2\), impossible. For \(S=m-P\), the identity \(zS'=\lambda^2z^2-2mS+S^2\) gives nonnegative Taylor coefficients. Thus on \(|z-\rho|\le\varepsilon d_j\),
\[
 |S(z)-S(\rho)|\le S(\rho+\varepsilon d_j)-S(\rho)\le P(\rho).
\]
Here \(P\) has reverted to the radial logarithmic derivative of the individual mode. In particular \(|P(z)|\le 2P(\rho)\le C M n_j^{p-1}\). Integrating it bounds relative changes of either amplitude and its reciprocal by \(e^{C\varepsilon L_j}\). Complex time and angle radii \(\varepsilon n_j^{-3}\) cost the same factor per trigonometric term. With small fixed \(\varepsilon\), the weak ratio absorbs all such costs. The leading denominator remains bounded below by \(c(Mn_j^{p-1})^4\) by separation from the turning points.

For more detail, differentiate the fixed number of derivatives in \(U\) first. Treat the step and its first four unit-argument derivatives as independent variables in fixed complex neighbourhoods of their bounded ranges. Radial differentiations of cutoffs introduce only powers of \(d_j^{-1}\). Apply Cauchy estimates on slightly smaller disks to the other factors. The dominant term of \(C\) is \(-D_{\rm dom}^2/\rho^2\), separated from zero on these disks. Every correction to \(C,D\) contains a weak ratio, even with complex step variables. The polynomial division has bounded degree, and \(B_1\) retains the factor \(E\). There are finitely many trigonometric factors before exponentiating \(g_1\), which itself stays exponentially small. Thus a sufficiently small fixed \(\varepsilon\) absorbs all phase growth and polynomial costs. Each term of \(U\) retains a weak factor. The same exponential estimate for \(F\) holds on the inner annuli \(j\ge1\). On the outermost annulus it holds away from the top endpoint, with constants depending on that distance. The potential there is zero near the top. Rescale by \(n_j^{-3}\) in each variable. The real step jets have bounded \(G^\sigma\) norms there since \(n_j^{-3}/d_j\) is bounded. Cauchy estimates and composition give order \(k\) bounds
\[
 C e^{-c M n_j^{p-3}} C_1^k n_j^{3k}(k!)^\sigma.
\]
Indeed the ordered inner derivative orders obey \(\prod_i(k_i!)^{\sigma-1}\le(k!)^{\sigma-1}\), and compositions cost at most an exponential in \(k\). Trade half the decay for \(C_2^k(k!)^{3/(p-3)}\) by maximising over \(n_j\). The remaining exponential tends to zero at \(\rho=1\) at each order and is bounded by \(Ce^{-cM}\). The extension by zero is therefore smooth with the claimed joint \(G^s\) bounds. Polar and Cartesian coordinates are related by analytic charts on the annuli. A finite cover near the unit circle suffices. The outer pure mode extends a fixed distance by the turning-point margin. This proves Proposition~\ref{prop:collar}.\hfill\(\square\)

\clearpage
\subsection{Continuation through the last zeros}
For the metric application only the collar and its pure outer mode are needed. Proposition~\ref{prop:wave} asks in addition for a wave identically one outside a compact set. The next construction supplies precisely that extra condition.

\begin{prop}[Constant exterior]\label{prop:global}
The preceding pair for any one sufficiently large \(M\) can be changed outside \(\rho_0\) so that \((F,U)=(1,0)\) before radius \(2\), retaining reality, \(2\pi\) periodicity and global uniform \(G^s\) bounds for that pair.
\end{prop}
\begin{proof}
Use a short interval beyond \(\rho_0\) where the outer mode is \(A\cos\psi\), \(A>0\) and \(d=m_0^2/\rho^2-\lambda_0^2>0\). Choose a radial \(G^s\) step \(b\) from 0 to 2 there, strictly increasing through 1 with \(b'>0\) at that crossing. Such a step is obtained by integrating a positive interior Gevrey bump. Put \(X=\cos\psi\), \(h_2=X+b\) and \(v=A h_2\). Since \(\mathcal L(AX)=0\) and \(A''+\rho^{-1}A'=dA\), the radial summand \(Ab\) gives
\[
 E=\frac{\mathcal L v}{A}
 =-\frac{(Ab)''+\rho^{-1}(Ab)'}{A}
 =-b''-(2A'/A+1/\rho)b'-db .
\]
Writing \(a=A'/A\), we have
\[
 P=Q(\dd v/A,\dd v/A)=-d(1-X^2)-(a h_2+b')^2,\qquad
 P_0=P|_{X=-b}=-d(1-b^2)-(b')^2 .
\]
This is strictly negative for \(0\le b<1\) and equals \(-(b')^2<0\) at \(b=1\). By compactness \(P_0\) stays bounded away from zero through \(b\le1+2\eta_1\) for some small \(\eta_1>0\). There set \(\alpha=-E/(2P_0)\), \(g_1=\alpha h_2\) and \(F=v e^{g_1}\). Then
\[
 E+2\alpha P=2\alpha(P-P_0)
 =h_2\,2\alpha\big[d(X-b)-a^2h_2-2ab'\big].
\]
Use the preceding product-rule formula for \(U\) with \(h_2\) in place of \(h_1\) and \(B_1=2\alpha[d(X-b)-a^2h_2-2ab']\). It gives \(\mathcal L F+UF=0\) without dividing by \(h_2\). In particular at the last zero \(b=1,\ X=-1\), we have \(\mathcal L F/A=E+2\alpha P_0=0\).

For \(b>1\) the field is strictly positive. Starting after \(b=1+\eta_1\), turn \(\alpha\) smoothly to zero using a Gevrey cutoff completed before \(1+2\eta_1\), taking \(F=v\exp(\alpha h_2)\). On this positive patch define \(U=-\mathcal L F/F\). The two formulas coincide on their overlap. When \(b=2\), interpolate from the positive \(A(X+2)\) to 1 by a radial Gevrey convex combination still inside the short interval. Keep the quotient formula until constant. Initially \(E=0\) on the pure-mode overlap. All joins are thus exact. Periodicity and compactness of the nonconstant spatial region give joint uniform bounds.
\end{proof}
\standout{\textbf{Why the slope matters.} At \(b=1\) the two angular zeros merge. A cutoff flat at that crossing would make both terms in \(P_0\) vanish. The nonzero radial derivative is what permits division at the last zero.}
This last extension need not have an exponentially small potential.  For the energy estimates in Appendix~\ref{sec:sharp} we use Proposition~\ref{prop:collar} alone and extend its potential by zero.

% Appendices B--E. Quantitative results.

\clearpage
\phantomsection
\pdfbookmark[1]{Quantitative extensions}{quantitative}
\begin{center}
{\large\bfseries Quantitative extensions}\par
\end{center}
\noindent Appendices B--E give proposed estimates for independent scrutiny. They are logically separate from the main results. Appendix B treats every real smooth potential of small amplitude in a fixed box. Appendix C optimises over conformal factors and allows a measurement anywhere in the diamond. Appendix D fixes a finite list of accessible modes. Appendix E bounds the cost of a quantum code at fixed logical dimension. The estimates concern the incoming field energy and impose no resource bound on the recovery channel.

\chap{Quantitative recovery}{Recovery from a bound on the potential}\label{sec:lower}
\noindent Work in \(3+1\) dimensions in fixed dimensionless coordinates. Use the geometry of \eqref{eq:geometry} with any fixed \(0<b<R\), \(m\ge0\), and a compact spacetime box. Set \(\Box=\partial_t^2-\Delta\). Let \(V\) be any real smooth potential supported there, \(v=\|V\|_\infty\), and evolve the free mass-\(m\) incoming vacuum by \(\Box+m^2+V\). On Fock space use the incoming Hamiltonian \(H_0=\dd\Gamma(\omega)\), \(\omega(p)=(|p|^2+m^2)^{1/2}\). For normal global joint states of field and finite reference let
\[
 \epsilon_V(E)=\tfrac12\inf_{\mathcal R}\ \sup_{k,\,\rho(H_0\otimes I_k)\le E}
 \big\|\rho\circ[(\iota-\mathcal R)\otimes\id_k]\big\| .
\]
Here \(\mathcal R:\A_V(B)\to\A_V(O)\) is normal unital completely positive, and \(\iota\) is inclusion. Field energies are means unless a spectral cutoff is specified. This is \eqref{eq:error} for the rescaled free field, with \(H_0=\Hin\). Constants may change and depend on the fixed data.
\begin{thm}[Proposed amplitude estimate]\label{thm:rate}
For \(N\ge1\) with \(Cve^{CN}\) sufficiently small,
\[
 \epsilon_V(E)\le C\big[\sqrt{E/N}+(1+N)(ve^{CN}+e^{-cN})\big].
\]
In particular for \(0<v\ll1\), \(\epsilon_V(E)\le C[\sqrt{E/\log(1/v)}+v^\alpha]\) for some \(\alpha>0\). No derivative of \(V\) enters these constants.
\end{thm}
\topic{Logic of the argument}
A change of Cauchy coordinates is small on the incoming energy cutoff. An invisible wave's low spherical harmonics can be obtained from its high ones on the base, modulo data zero on that base. A symplectic adjoint then produces tube observables. A vacuum auxiliary field repairs the canonical commutators. Exponential angular suppression controls the final erasure against \emph{every} bounded base effect, with reference.
\topic{Notation}
Write \(\bH=L^2(\R^3,\dd^3p;\C)\), \(J=i\), \(\sigma(z,y)=2\operatorname{Im}\ip zy\), \(C_0z(p)=\overline{z(-p)}\). Use unitary Fourier transforms centred at \(x_c\). The real phase space is encoded by
\[
 z=2^{-1/2}(\sqrt\omega\,\widehat q+i\omega^{-1/2}\widehat\pi),\qquad
 W=(1+\omega^{-1})^{1/2},\qquad \W(z)=\exp[a^*(z)-a(z)].
\]
Write \(\sharp\) for the symplectic adjoint, \(+\) and \(-\) for complex-linear and antilinear parts, and \(\Schat_p\) for Schatten ideals, with realification when needed. Start weighted assertions away from zero momentum and extend by the estimates. \(W^{-1}\) is bounded.

\pagepart{Fock estimates}{Two estimates for the incoming representation}
\begin{lem}[Implementation on an energy cutoff]\label{lem:impl}
Suppose \(K^\sharp=-K\) and \(d=\|WK_+W\|+\|WK_-W\|_{\Schat_2}<\infty\). There is an implementer \(U\W(z)U^*=\W(e^Kz)\) with
\[
 \|(U-I)\one_{[0,L]}(H_0)\|\le C(1+L)d .
\]
The same bound holds on a fixed finite sum of copies with summed energy.
\end{lem}
\begin{proof}
Write \(h=K_+\), \(K_-z=k\bar z\) in an orthonormal basis. Skewness gives \(h^*=-h,\ k^T=k\). On finite-particle vectors take \(G=\dd\Gamma(h)+(a^*(k)-a(k))/2\), with \(a^*(k)=\sum k_{ij}a_i^*a_j^*\). Here \(a(k)=a^*(k)^*\). The commutator with \(a^*(z)-a(z)\) is that field at \(Kz\). The bound through particle number \(n\) is \(Cd(n+2)\) and the number rises by at most two. Thus finite-particle vectors are analytic. The analytic vector theorem gives the skew-adjoint closure. For small time the two power series with one intervening linear field converge on this core by the same factorial bound. This gives covariance of the linear fields, then of their exponentials by essential self-adjointness, and iteration gives time one. For the general theory of quadratic bosonic Hamiltonians see \cite{Der}.

Diagonal terms in \(\|\dd\Gamma(h)\psi\|^2\) are bounded by \(d^2\langle H_0\rangle\) since \(h^*h\le d^2\omega\). Distinct legs cost \(d^2\omega_i\omega_j\) in form by sandwiching each factor with \(\omega^{-1/2}\). For example the bounded middle factor on two distinct legs is
\((\omega^{-1/2}h^*\omega^{-1/2})_i(\omega^{-1/2}h\omega^{-1/2})_j\).
Double annihilation is controlled by Cauchy--Schwarz in the two momenta,
\[
 \|a(k)\psi\|^2\le d^2\int\omega_p\omega_q\|a_pa_q\psi\|^2\,\dd^3p\,\dd^3q
 \le d^2\|H_0\psi\|^2.
\] Double creation adds \(4\langle\dd\Gamma(kk^*)\rangle+2\|k\|_{\Schat_2}^2\|\psi\|^2\), and \(kk^*\le d^2\omega\). Particle truncation and closedness put the whole energy cutoff in the domain, even for zero mass. Integrate the group once.
\end{proof}
\begin{lem}[Transport of incoming data]\label{lem:S}
Let \(S\) carry free time-zero data back freely to \(t_-\) before the box and time zero, then forward with \(V\) to time zero. For small \(v\), \(S=\exp K\) with \(d\le C v\) in Lemma~\ref{lem:impl}.
\end{lem}
\noindent\textit{Proof.}
In the free interaction picture the perturbation is a rotation of \((q,\pi)\mapsto(0,-V(t)q)\). More explicitly with \(\mathcal F\) the unitary Fourier transform, the unrotated generator on labels sends \(z\) to
\[
 -\tfrac i2\omega^{-1/2}\mathcal F V(t)\mathcal F^{-1}\omega^{-1/2}(z+C_0z).
\]
Free conjugation multiplies its linear kernel by the difference-frequency phase and its antilinear kernel by the sum-frequency phase. After inserting \(W\) on both sides, the two parts factor, up to constants, rotations and conjugation, through
\[
 T^*V(t)T,\qquad T=\chi(x)\mathcal F^{-1}\omega^{-1/2}W ,
\]
where \(\chi\) equals one on the spatial support and is smooth compactly supported. The low part \(|p|\le1\) is Hilbert--Schmidt since the worst multiplier is \(C/|p|\).

\topic{Integrating the generator}
On \(K_0<|p|\le2K_0,\ K_0\ge1\), the operator norm of \(T\) is \(O(K_0^{-1/2})\) and its Hilbert--Schmidt norm \(O(K_0)\) by the kernel integral. Consequently its \(\Schat_8\) norm is at most \(C K_0^{-1/8}\) by interpolation. Sum dyadically. Each weighted perturbation \(WX_tW\) is in \(\Schat_4\) with norm \(O(v)\), and blocks containing low momentum are in \(\Schat_2\). Products of at least two lie in \(\Schat_2\) by inserting \(W^{-2}\) and using Schatten H\"older. The integrated time-ordered terms of degree at least two sum to \(O(v^2)\), with factorial volume for each ordered simplex.
\topic{The first pair term}
For both momenta high, the squared weighted antilinear kernel integrated in time is bounded by a constant times
\[
 \frac{|\widehat A(\omega_p+\omega_q,p+q)|^2}{\omega_p\omega_q},\qquad
 A(t,x)=\one_{[t_-,0]}(t)V(t,x).
\]
Here the hat is a spacetime Fourier transform with the appropriate time sign. A sign reversal changes none of the estimates. The abrupt endpoint at zero is allowed. For nonnegative \(F\),
\begin{equation}
 \int\frac{F(\omega_p+\omega_q,p+q)}{\omega_p\omega_q}\,\dd^3p\,\dd^3q
 \le 2\pi\int F(\tau,k)\,\dd\tau\,\dd^3k . \label{eq:phasevolume}
\end{equation}
Indeed fix \(k=p+q\ne0\), orient polar coordinates about \(k\) and put \(a=\omega_p,\ b'=\omega_{k-p}\). After azimuthal integration the measure becomes \(2\pi\,\dd a\,\dd b'/|k|\). The function \(\omega\) is even and 1-Lipschitz, so \(|a-b'|\le|k|\). At fixed \(\tau=a+b'\) the allowed interval of \(a\) has length at most \(|k|\). The exceptional set \(k=0\) is null. Applying \eqref{eq:phasevolume} and Plancherel bounds the squared Hilbert--Schmidt norm by \(C\|A\|_2^2\le C v^2\).

Thus \(W(S-I)W\) is \(O(v)\) in \(\Schat_4\) and its antilinear part is \(O(v)\) in \(\Schat_2\). Powers of order at least two have the latter property in both parts. The logarithm series converges for sufficiently small \(v\) with the asserted bounds. Conservation of the Wronskian gives \(S^\sharp=S^{-1}\), hence \((\log S)^\sharp=-\log S\). This proves Lemma~\ref{lem:S}.\hfill\(\square\)
\topic{Direction of transport}
In the incoming representation the operator labelled by physical data \(z\) is \(U_S^*\W(z)U_S=\W(S^{-1}z)\). A vector is represented in the time-zero coordinates by \(U_S\psi\). Apply Lemma~\ref{lem:impl} on the \emph{incoming} cutoff. This avoids assuming that an evolved vacuum has finite instantaneous energy.

\pagepart{Sideways propagation}{A radial reconstruction operator}
\noindent In time-zero coordinates let \(\cK(D)\) be the closed real span of labels for real test sources in \(D\). Smooth compact data in \(B_0=\{r<R,t=0\}\) generate \(\cK(B)\) by the time cutoff argument. By the Green pairing, \(y\in\cK(O)^\sigma\) precisely if its solution \(w_y\) vanishes there distributionally. Let \(\mathcal Z\) be the closed subspace with both data zero on \(B_0\). Let \(P\) keep spherical harmonics through degree \(N\) and \(Q=I-P\). These projections preserve base support and commute with \(\omega\) and \(W\).
\begin{lem}[Radial operator]\label{lem:rad}
There is a real-linear \(A=PA\) such that
\[
 A\mathcal Z\subset\mathcal Z,\qquad Py-Ay\in\mathcal Z\quad(y\in\cK(O)^\sigma),
 \qquad \|WAW\|_{\Schat_2}\le C v e^{CN}.
\]
\end{lem}
\noindent\textit{Proof.}
Fix \(0<a<b\), \(R_1>R\). For each real harmonic of order \(\ell\le N\) solve, from zero data in \(r\) at \(a\),
\[
 (\partial_r^2-\partial_t^2)z=[\ell(\ell+1)/r^2+m^2]z+(rVw_y)_{\ell j}
       \quad (a<r<R_1).
\]
Use the time-zero value and time derivative of \(z/r\), extended by zero inside \(a\) and cut off smoothly beyond \(R\) before \(R_1\), as the data of \(Ay\). For \(y\in\mathcal Z\) the source is zero in \(r+|t|<R\) by ordinary finite propagation. Sideways finite propagation proves the first inclusion. For invisible \(y\), \(rw_y\) and its low modes vanish near the inner cylinder in the open triangle. Their projected equation has exactly the indicated source. Uniqueness there proves the second inclusion. For rough waves convolve in \(t\) inside smaller triangles, convolving the whole prescribed source. The remaining coefficient depends only on \(r\), and the smoothed equation gives radial regularity. Pass to the limit by continuity of the Cauchy data distributions and the trace estimate below.
\topic{Input compactness}
For \(y=Wx\) and \(x\) initially smooth away from momentum zero, cut the initial data off on a large fixed ball containing the needed domains of dependence. Their \(H^{1/2}\oplus H^{-1/2}\) norm is \(\le C\|x\|\). At low frequencies the worst multiplier is \(1/|p|\), locally square integrable, giving local bounds also after spatial differentiation. At high frequencies use the definition of \(z\). Propagate by the free wave formula and Gronwall. Only \(\|Vw\|_{H^{-1/2}}\le v\|w\|_2\) is required, so the bound is uniform. The estimates use inhomogeneous Sobolev norms. Working first away from frequency zero is legitimate since \(W^{-1}\) is bounded and the resulting weighted map extends by density.

\topic{Two compact maps}
With smooth cutoffs on a slightly larger box these bounds imply a spacetime \(H^{1/2}\) bound by
\[
 2|\tau|\le\langle p\rangle+\tau^2/\langle p\rangle.
\]
Indeed the two terms use the \(L^2_t H^{1/2}_x\) bound on the solution and \(L^2_t H^{-1/2}_x\) bound on its time derivative. Put the cutoff function on a four-dimensional torus. The embedding \(H^{1/2}\hookrightarrow L^2\) is in \(\Schat_{10}\), because \(\sum_{\nu\in\mathbb Z^4}\langle\nu\rangle^{-5}<\infty\). Thus the map \(x\mapsto w_{Wx}\) restricted to the source box is \(\Schat_{10}\) uniformly. Multiplication by \(V\) costs \(v\) on \(L^2\). Multiplication by \(r\) and angular analysis give the radial \(L^2(\dd r\,\dd t;\ell^2)\) source.
\topic{Output compactness}
Treat \(r\) as time. For a general forcing \(f\) in this last space, differentiate the sum of squares of the \(L^2_t\) norms of \(\partial_r z,\partial_t z,(N+1)z\), summing over modes. The two principal terms cancel by integration by parts. The derivative of the square root is at most \(C(N+1)\) times itself plus \(\|f(r)\|\), since the coefficient is \(O((N+1)^2)\). The full right side \(G\), including the multiple of \(z\), has \(L^2\) norm at most \(C e^{CN}\|f\|_2\).

For smooth data the one-dimensional wave formula gives
\[
 (\partial_r\pm\partial_t)z(r,0)=\int_a^r G(s,\pm(r-s))\,\dd s.
\]
For each \(s\) take the \(L^2_r\) norm after multiplication by \(\one_{r>s}\), then integrate in \(s\). Minkowski and Cauchy--Schwarz give bounded traces in \(L^2_r\). Integrating the radial derivative from zero value at \(a\) gives \(H^1_r\) for the first datum even across \(a\). This extends by density.

On a larger radial circle, \(H^1\oplus L^2\hookrightarrow H^{1/2}\oplus H^{-1/2}\) is in \(\Schat_{5/2}\) per mode by \(\sum_{k\ge1} k^{-5/4}<\infty\). Synthesise on the annulus with a final cutoff. The \(L^2,H^1\) polar formulas, interpolation and duality cost at most powers of \(N+1\). Passing to \(Wz\) is bounded for compactly supported data. At low momentum use duality of the second datum against cutoff plane waves and \(1/|p|\in L^2_{\rm loc}\).

The polynomial multiplicity is absorbed in \(e^{CN}\). Since \(1/10+2/5=1/2\), the two Schatten maps give exactly the claimed Hilbert--Schmidt estimate. This proves Lemma~\ref{lem:rad} without differentiating \(V\).\hfill\(\square\)

\pagepart{Quantum channel}{From a real graph to a normal channel}
\noindent Suppose \(Cve^{CN}\) is sufficiently small. Here \(Q\) denotes the high angular projection. Define
\[
 D=(I-AP)^{-1}AQ:Q\bH\longrightarrow P\bH,\qquad T=-D^\sharp .
\]
The real Neumann series for \((I-AP)^{-1}\) converges, preserves \(\mathcal Z\) since \(A,P\) do, and gives \(\|WDW\|_{\Schat_2}\le2\|WAW\|_{\Schat_2}\) by insertion of \(W^{-2}\). For invisible \(y\),
\[
 (I-AP)Py-AQy=Py-Ay\in\mathcal Z,\qquad Py-DQy\in\mathcal Z.
\]
Every \(u\in P\cK(B)\) pairs to zero with \(\mathcal Z\) by density of smooth interior data. Hence
\[
 \sigma(u+Tu,y)=\sigma(u,Py-DQy)=0,\qquad u+Tu\in\cK(O).
\]
The last conclusion uses double symplectic complementation of a closed real subspace. The minus sign in \(T\) is essential. The weighted Hilbert--Schmidt bound transfers to \(T\) because \(W\) commutes with the complex structure.
\topic{A second high sector}
Adjoin a vacuum copy of \(Q\bH\). On the low sector let \(Fu=(Tu,C_0Tu)\) take values in the two high sectors. As \(C_0\) is anti-symplectic, \(F^\sharp F=0\). On the resulting direct sum
\[
 K_F=\begin{pmatrix}0&-F^\sharp\\ F&0\end{pmatrix},\qquad
 K_F^\sharp=-K_F,\quad K_F^3=0,\quad e^{K_F}(u,0)=(u,Fu).
\]
The other product \(FF^\sharp\) need not vanish. Lemma~\ref{lem:impl} gives an implementer within \(C(1+L)ve^{CN}\) of the identity on the summed energy cutoff \(L\). The high sectors are reducing for the free energy so the same proof applies on them.

Conjugating a low Weyl operator gives \(\W(u+Tu)\otimes\W(C_0Tu)\). Slicing the auxiliary system in vacuum defines a normal unital completely positive map \(J_F\) into the tube on the low base algebra. Membership holds on Weyl products, then on the generated algebra by normality and bounded strong approximation. The base algebra factors into low and high algebras since the projections preserve smooth compact base data and the Fock vacuum factors. Let \(E_P\) erase the high algebra by its vacuum state, reinserting the identity. Use
\[
 \mathcal R_0=J_F E_P .
\]
No norm density of finite Weyl polynomials in the von Neumann algebra has been assumed.
\topic{Why locality matters}
At zero mass a low-energy vector can contain arbitrarily many soft particles of high angular momentum, particularly far from the apparatus. Global high-sector erasure would generally fail. The next estimate uses localisation of the measurement.

\pagepart{Quantum channel}{Checking erasure against arbitrary effects}
\begin{lem}[Local erasure]\label{lem:erase}
For \(L=\mu N\) with \(\mu>0\) small and fixed, a unit vector of spectral support \([0,L]\), with reference, obeys
\[
 |\langle\psi,(X-(E_P\otimes\id)X)\psi\rangle|
 \le C(1+L)e^{-cN}
\]
for every contraction in the joint base and reference algebra.
\end{lem}
\begin{proof}
Modes of energy \(>L\) are in vacuum. Swap only high angular modes with \(\omega\le L\) against a vacuum copy. Take smooth orthonormal shell bases \(e_i\) for \(s/2<\omega\le s,\ s=2^{-j}L,\ j\ge0\), in the high sector, supported away from zero and shell endpoints. Set \(s_i=s\). Localise each annihilator \(a_i\) by multiplying its two position and momentum profiles by a smooth \(\chi\) equal to one near the closed base, supported in \(r<R_2\). Write \(L_i\) for the localised operator. The two profiles before localisation are inverse Fourier transforms of \(\omega^{\pm1/2}e_i\), up to constants and conjugation. The omitted profiles are exterior, so their fields commute weakly with \(X\) on cutoff vectors, by approximation with exterior compact smearings and differentiation of commuting Weyl groups in matrix elements. No domain assumption on \(X\psi\) is needed.

Put \(d_i=C_\chi\sum_\pm\|\chi\mathcal F^{-1}\omega^{\pm1/2}e_i\|_{H^1}\). The annihilation bound with \(\omega^{-1/2}\) and the creation commutator give \(\|L_i^{(*)}\zeta\|\le d_i\|(1+H_0)^{1/2}\zeta\|\). At zero mass, control the multiplier \(|p|^{-1}\) near zero by the compact profile's \(L^1\) norm.

The Taylor polynomial of \(e^{ip\cdot x}\) through degree \(N\) and its spatial derivatives have no higher harmonics in \(p\). For \(|p|\le L,\ r<R_2\) the remainders through first derivatives are bounded by \(C(1+L)e^{R_2 L}(R_2L)^N/N!\). Choose \(\mu\) so this is exponentially small. Parseval in each shell basis and \(1/s_i\le1/\omega\) yield
\[
 \sum_i d_i^2/s_i\le C(1+L)^2 e^{-2c_0N}
 \int_{\omega\le L}(1+\omega^{-2})\,\dd^3p\le C'e^{-2cN}.
\]

For a finite set of modes use generator \(\sum_i(a_i^*b_i-b_i^*a_i)\) with auxiliary annihilators \(b_i\). The rotation preserves each shell number. Replacing energies by their upper endpoints on those shells gives a commuting operator between total energy and twice total energy. Thus the rotated vector \(\zeta\) has summed energy support through \(2L\). Each \(b_i\zeta\) has the same upper cutoff by the Fock momentum formula. For a finite set the generator acts only on finitely many shells with a positive lower energy, so differentiation on the cutoff is legitimate. In the derivative of the expectation replace \(a_i\) by \(L_i\) in the weak commutator. Moving \(b_i\) through \(X\) leaves terms bounded by \(\|L_i\zeta\|\|b_i\zeta\|\) or \(\|L_i^*b_i\zeta\|\), and adjoints. Hence the derivative is at most \(C\sqrt{1+2L}(\sum d_i^2/s_i)^{1/2}(\sum s_i\|b_i\zeta\|^2)^{1/2}\). The last squared factor is at most \(4L\), since \(\sum_i s_i b_i^* b_i\le 2H_{\rm aux}\). Integrate to \(\pi/2\) and exhaust the bases. The rotations converge strongly by finite-particle density. This implements the required erasure in expectation.
\end{proof}

\pagepart{Lower bound}{Putting the estimates together}
\begin{proof}[Proof of Theorem~\ref{thm:rate}]
Use \(\mathcal R(X)=U_S^*\mathcal R_0(U_S X U_S^*)U_S\), with the target represented in the incoming coordinates. Purify any joint input without changing field energy. Projection to incoming energy at most \(L=\mu N\) drops a vector of norm at most \(\sqrt{E/L}\). Keeping the projection unnormalised changes evaluation on the difference of two contractions by at most \(4\sqrt{E/L}\).

In both projected expectations replace \(U_S\psi\) by \(\psi\), at total cost \(C(1+L)v\), using Lemmas~\ref{lem:impl} and \ref{lem:S}. The conjugated effect lies in the ordinary time-zero base algebra. Use Lemma~\ref{lem:erase} and then Lemma~\ref{lem:impl} on the extra vacuum copy for \(J_F\). The two errors are bounded by \(C(1+L)e^{-cN}\) and \(C(1+L)ve^{CN}\), respectively. The estimates allow arbitrary identity factors. This proves the first assertion. Take \(N=\lfloor\theta\log(1/v)\rfloor\) with \(C\theta<1/2\) and absorb powers of \(N\) into the decaying exponentials to obtain the second. For \(v=0\), let \(N\) tend to infinity.
\end{proof}
\begin{cor}[Energy of a hidden signal]\label{cor:cost}
Let \(d_D=\frac12\|\rho|_{\A(D)}-\sigma|_{\A(D)}\|\). Define \(E_{\rm hide}(V,\gamma)\) as the infimum of the larger of the two incoming mean energies over normal pairs with \(d_O=0,\ d_B\ge\gamma\). Use \(+\infty\) for an empty class. For fixed \(0<\gamma\le1\) and sufficiently small \(v>0\),
\[
 E_{\rm hide}(V,\gamma)\ge c\gamma^2\log(1/v).
\]
Also any code tested on a maximally entangled input with tube leakage \(\ell\) and decoded Bell failure probability \(p_f\) satisfies \(1-d^{-2}-\ell-p_f\le\epsilon_V(E)\).
\end{cor}
\begin{proof}
Apply one near-optimal recovery to both inputs. Contractivity gives \(d_B\le d_O+2\epsilon_V(E)\). Absorb \(2Cv^\alpha\) into \(\gamma/2\) and square. For the code, replace the joint tube restriction by the product of its tube marginal and \(I_d/d\). After recovery and decoding, its Bell probability is \(1/d^2\). The two replacements cost at most the two stated errors.
\end{proof}
\topic{Dependence on the field and the apparatus}
The estimate is for a bounded spacetime box and a free incoming Hamiltonian. For a minimal massless scalar \(V_H=-\Box H/H=H^2R_g/6\) by \eqref{eq:VH}. Other components of curvature may be large while this vanishes. The proof does not give a rate for arbitrary changes of the principal part. The finite-matrix refinement of Theorem~\ref{thm:recovery} is separate. This argument gives no bound on the matrix size needed to attain a given rate.

\clearpage
\chap{Matching upper bound}{Matching bounds for the full diamond}\label{sec:sharp}
\noindent Return to the radii of \eqref{eq:geometry}. Fix \(s>1\), \(m,\xi\) with \((m,\xi)\ne(0,1/6)\). Allow positive \(G^s\) factors \(H\) equal to 1 outside \(D_{12}=\{|t|+|x|<12\}\) and throughout \(y\le-1/2\). Use \(g=H^2\eta\) and its incoming vacuum representation. Since the field rescaling \(w_{\rm field}=H u\) preserves the symplectic form and supports, the relevant equation is \(\Box+m^2+V_H\) with
\[
 V_H=m^2(H^2-1)-(1-6\xi)\Box H/H .
\]
Denote by \(\mathfrak E(\epsilon,\gamma)\) the infimum of \(E_{\rm hide}(V_H,\gamma)\) over these factors with \(0<\|V_H\|_\infty\le\epsilon\). A pair must agree exactly on \(O\). It may be distinguished using any measurement in \(B\).
\begin{thm}[Proposed matching bounds]\label{thm:sharp}
For fixed \(0<\gamma\le1\) and sufficiently small \(\epsilon>0\),
\[
 c\gamma^2\log(1/\epsilon)\ \le\ \mathfrak E(\epsilon,\gamma)\
 \le\ C\gamma^2\log(1/\epsilon).
\]
The constants can be fixed independently of the gap if the smallness threshold may depend on it. The upper construction at \(\gamma=1\) gives pure finite-energy Hadamard preparations that are distinguishable with certainty and agree on the even algebra as well. The constructed factors approach 1 in \(C^\infty\). The same order holds along the constructed family in terms of its actual nonzero potential amplitude.
\end{thm}
\noindent\textit{Proof.}
The lower bound follows from Corollary~\ref{cor:cost}. To prove the upper bound put \(Y=R-1=15/4,\ \delta=1/100,\ h=\delta Y\). In Proposition~\ref{prop:collar} use
\[
 (t',x'_1,x'_2)=(\delta t,1+\delta y,\delta z),\qquad
 \rho=\sqrt{(1+\delta y)^2+\delta^2z^2},\qquad
 \theta=\arg(1+\delta y+i\delta z).
\]
As illustrated in Figure~\ref{fig:cap}, the maximum \(\rho\) on the closed base is \(\rho_0=1+\delta Y\), by the triangle inequality about \(x_c\). The same bound holds throughout \(B\). For \(y\le-1/4\) there, \(2y+\delta(y^2+z^2)<0\) since \(|x|<23/4\). Thus the planar wave vanishes throughout the patch where the half-space cutoff will change the equation. It vanishes on \(O\).

Write \(f=e^{mw}F_M(t',\rho,\theta)\), where \(w\) is the spectator coordinate. Then \((\Box+m^2+u_M)f=0\) on \(B\) for \(u_M=\delta^2 U_M(t',\rho,\theta)\). The latter is defined everywhere using the zero exterior. It has joint Gevrey bounds with prefactor \(Ce^{-cM}\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small\sffamily]
\fill[pale] (1.95,0) circle (1.64);
\draw[slate] (1.95,0) circle (1.64);
\draw[slate!65,->] (.1,0) -- (4.3,0) node[right] {\(y\)};
\fill[teal] (1.95,0) circle (.087);
\fill[rust] (2.64,0) circle (.06);
\node[teal] at (1.74,-.45) {\(O_0\)};
\node[rust] at (2.64,.42) {\(p_*\)};
\node[ink] at (1.95,1.1) {Base \(B_0\)};
\draw[rust,->,thick] (2.94,.1) -- (3.53,.1);
\draw[slate!60,dashed] (3.59,.16) -- (5.55,1.57);
\draw[slate!60,dashed] (3.59,-.16) -- (5.55,-1.57);
\fill[pale] (5.55,-1.57) -- (5.55,1.57) -- (9.1,1.57)
 -- plot[domain=2.5:-2.5,samples=42] ({10.1-1.5*\x*\x/9.5},{.628*\x}) -- cycle;
\draw[slate,thick] plot[domain=-2.5:2.5,samples=42] ({10.1-1.5*\x*\x/9.5},{.628*\x});
\draw[teal!85,fill=teal!20] (7.10,-.628) rectangle (8.60,.628);
\node[teal] at (7.85,0) {cap};
\draw[slate,<->] (7.10,-.83) -- (8.60,-.83);
\node[ink] at (7.85,-1.22) {\(M^{-1}\)};
\draw[slate,<->] (6.85,-.628) -- (6.85,.628);
\node[ink] at (6.18,0) {\(\frac{2}{\sqrt M}\)};
\draw[rust,->] (11.2,0) -- (10.15,0);
\node[align=left,anchor=west,text width=3.9cm,ink] at (11.22,0) {Limiting base edge in scaled coordinates\\[1mm]\(\displaystyle S=Z^2/(2R)\)};
\end{tikzpicture}
\caption{Central slice and enlarged cap at \(w=0\). Here \(S=M(Y-y)\) and \(Z=\sqrt M z\). The right-hand panel uses the large-\(M\) boundary.}\label{fig:cap}
\end{figure}

\pagepart{Matching upper bound}{Why the initial energy stays bounded}
\noindent Realize \(V_H=u_M\) wherever needed in \(B\). Use the positive square root \(H_{\rm loc}=(1+u_M/m^2)^{1/2}\) in the massive case \(\beta=1-6\xi=0\). Otherwise solve with zero perturbation data
\[
 H_{\rm loc}=1+b_1,\qquad
 \Box b_1=\beta^{-1}\big[m^2(2b_1+3b_1^2+b_1^3)-u_M(1+b_1)\big].
\]
The weighted integral argument of Theorem~\ref{thm:class} applies with \(e^{-cM}\) in place of \(\delta_n^2\). With the fixed cutoffs of \eqref{eq:patch} set \(H=1+\chi\vartheta(H_{\rm loc}-1)\). This yields
\[
 \|H-1\|_{C^k}\le C_k e^{-cM},\quad
 \|V_H\|_\infty\le C e^{-cM},\qquad
 (\Box+m^2+V_H)f=0\quad\text{in } B .
\]
Use the rescaled Cauchy data \((f,\partial_t f)\) at zero multiplied by a smooth cutoff equal to one for \(r\le R\) and zero for \(r\ge R+2/M\), with first derivatives bounded by \(CM\). The pure outer mode exists across this collar. Denote the resulting compact data by \((q_M,\pi_M)\). Their evolved field equals \(f\) throughout \(B\), including the entire tube, by both time directions of finite propagation.
\topic{A cap estimate}
Put \(s_0=Y-y\). For \(r\le R+2/M\), \(s_0\ge-2/M\) and
\[
 z^2+w^2\le(s_0+2/M)(2R+2/M),\qquad
 \rho_0-\rho=\delta s_0-\frac{\delta^2z^2}{\rho+1+\delta y}
 \ \ge c_0(s_0)_+-C/M .
\]
The fixed \(\delta\) is small enough since \(1+\delta y>0.9\) on this region for large \(M\). On the pure outer mode integrate the logarithmic derivative, and bound the angular and time frequencies by \(CM\). Below the pure collar, Proposition~\ref{prop:collar} gives exponential decay, which implies the same bound after decreasing \(c\) since \(s_0\) stays bounded. Thus
\[
 |q_M|+M^{-1}(|\nabla q_M|+|\pi_M|)\le C e^{-cM(s_0)_+}.
\]
The cross-sectional area at fixed \(s_0\) is at most \(C(s_0+2/M)\). Consequently
\[
 \|q_M\|_2^2\le C/M^2,\qquad
 \|\nabla q_M\|_2^2+\|\pi_M\|_2^2
 \le C M^2\int_{-2/M}^{2R+2/M}(s_0+2/M)e^{-2cM(s_0)_+}\dd s_0\le C .
\]
A fixed-time energy estimate back to the free slice bounds the unit displacement energy by \(C\). Normalizing at the fixed site \(p_*\) would destroy this estimate.

\pagepart{Matching upper bound}{A localised quadrature at the correct scale}
\noindent Choose a nonzero nonnegative smooth \(\zeta(S,Z,W')\) compactly supported in \(1<S<2,\ Z^2+(W')^2<1\). Put
\[
 \zeta_M=\zeta(Ms_0,\sqrt M z,\sqrt M w),\qquad
 b_M=M^{-1}\partial_z\big[M^2\zeta_M\sin(m_0\theta)\big].
\]
For large \(M\) this cap lies strictly in \(B_0\) since \(z^2+w^2<1/M<2Rs_0-s_0^2\). Its volume is of order \(M^{-2}\). The mode there is pure and \(A_0\) is bounded above and below by positive constants, since \(\rho_0-\rho=O(M^{-1})\). Let \(Q_M\) be the time-zero \emph{rescaled} field smeared by \(b_M\). Its spectral projections belong to the algebra of any sufficiently thin open neighbourhood of that compact cap inside \(B\), by the time-slice cutoff. The displacement translates \(Q_M\) by
\[
 c_M=\int q_M b_M\,\dd^3x\ge c>0 .
\]
Indeed, expanding \(b_M\) gives the leading integrand
\(M^2\zeta_M e^{mw}A_0(m_0/M)\partial_z\theta\,\cos^2(m_0\theta)\).
The term differentiated on the bump contributes at most \(C M^{-1/2}\). On the cap \(m_0/M\asymp1\) and \(\partial_z\theta=\delta(1+\delta y)/\rho^2\ge c\). Bound the positive prefactor below and integrate the remaining squared cosine. In the scaled variable \(Z\) the phase derivative is \(\gtrsim\sqrt M\), with bounded second derivative. One integration by parts on the doubled phase gives the mean \(1/2\) up to \(O(M^{-1/2})\).
\topic{Vacuum fluctuations}
The derivative in the definition of \(b_M\) avoids a delicate low-momentum estimate. With the homogeneous Sobolev norm defined by the Fourier multiplier \(|p|^{-1}\),
\[
 cM\le\|b_M\|_2\le CM,\qquad
 \|b_M\|_{\dot H^{-1}}\le C,\qquad \|\nabla b_M\|_2\le CM^2 .
\]
The lower bound follows from \(c_M\) and \(\|q_M\|_2\). The negative norm uses \(|p_z|/|p|\le1\) and \(\|M\zeta_M\|_2\le C\). Hence
\[
 \|\omega^{-1/2}\widehat b_M\|_2^2\le\|b_M\|_2\|b_M\|_{\dot H^{-1}}\le CM,
 \qquad
 \|\omega^{-1/2}\widehat b_M\|_2^2\ge
 \frac{\|b_M\|_2^4}{\|\omega^{1/2}\widehat b_M\|_2^2}\ge cM .
\]
For the last step use \(\|\omega^{1/2}\widehat b_M\|_2^2\le\|b_M\|_2\|\omega\widehat b_M\|_2=O(M^3)\). Both bounds include \(m=0\).

\pagepart{Matching upper bound}{From the cap to a perfect bit}
\noindent Let \(g_M\) be the incoming one-particle profile of \(Q_M=a^*(g_M)+a(g_M)\), and let \(s_M^2=\|g_M\|^2\) be its vacuum variance. At time zero the data for its Weyl group are \((0,b_M)\), with labelling phase immaterial to the norm. Lemma~\ref{lem:S} bounds \(S,S^{-1}\) uniformly in one-particle norm. The fixed-slab classical energy estimate bounds the energy of these data propagated to the incoming slice. Thus
\[
 cM\le s_M^2\le CM,\qquad \|\sqrt\omega\,g_M\|^2\le C M^2.
\]
Let \(D_M(a)\) implement the invisible displacement from \((q_M,\pi_M)\). Take a fixed nonzero even real \(0\le F\le1\) smooth and compactly supported in \((-1,1)\). Set
\[
 \Psi_0=\frac{F(Q_M/s_M)\Omega}{\|F(Q_M/s_M)\Omega\|},\qquad
 \Psi_\pm=D_M(\pm2s_M/c_M)\Psi_0.
\]
The normalised mode has a standard Gaussian law. The filter probability is fixed, and the postselected vector in that oscillator is a fixed Schwartz wavefunction with bounded mean particle number. Its energy is at most \(C\|\sqrt\omega\,g_M\|^2/s_M^2\le CM\). The translation has classical energy at most \(C s_M^2/c_M^2\le CM\). The square root of the total energy is bounded by the sum of the two square roots, by the annihilation formula for a Weyl shift. Both states therefore cost at most \(CM\).

Their tube restrictions agree by commutation, their parity relation gives equal even restrictions, and their \(Q_M\) distributions lie on opposite sides of zero. The smoothness argument of Lemma~\ref{lem:modes} proves the Hadamard property. The potential cannot vanish identically, since the nonzero readout and exact tube agreement contradict flat equality. Choose \(M\) the least sufficiently large integer above \(c^{-1}\log(C/\epsilon)\) using the exponential potential bound. For \(1/2\le\gamma\le1\) this costs at most \(4C\gamma^2 M\). For \(0<\gamma<1/2\) omit the filter and use opposite coherent shifts of magnitude \(\sqrt{2}s_M\erf^{-1}(\gamma)/c_M\). The sign test gives distance at least \(\gamma\) and the bounded derivative of \(\erf^{-1}\) on this interval gives cost \(C\gamma^2 M\). This proves the upper inequality in Theorem~\ref{thm:sharp}. The lower inequality with \(v_M=\|V_H\|_\infty\) also forces \(\log(1/v_M)=O(M)\). The reverse comparison follows from \(v_M\le Ce^{-cM}\).\hfill\(\square\)
\standout{\textbf{Scope of the match.} The cap has longitudinal size of order \(M^{-1}\), transverse size \(M^{-1/2}\) and carrier frequency of order \(M\). It approaches \(r=R\) on the central time slice. The observer's travel time approaches its causal limit. No upper estimate of this order at a fixed interior station follows.}
\noindent In physical units multiply the dimensionless energy by \(\hbar c/L_{\rm lab}\), where \(L_{\rm lab}\) is the length unit. The detector work, postselection overhead and preparation of the metric are excluded. The infimum over metrics matters. For many individual metrics there is no hidden pair at any energy.

\clearpage
\chap{Fixed probes}{The cost of using fixed modes}\label{sec:fixed}
\noindent The readout in Appendix~\ref{sec:sharp} changes with the metric. We can test that dependence without assuming a specific gate sequence. Here a fixed set of modes means a finite list of fixed real smooth compactly supported spacetime tests in \(B\), with \emph{real linearly independent} free solution labels. This includes a single nonzero free quadrature. Measure arbitrary bounded observables in the algebra generated by all real multiples of those tests. Call the distance on this algebra \(d_{\rm modes}\).
\begin{thm}[Finite-mode obstruction]\label{thm:fixed}
For the potential class of Theorem~\ref{thm:rate} and any such list, suppose normal states of mean energies at most \(E\) agree on the tube. For each \(k>0\) and fixed \(0<\gamma\le1\),
\[
 d_{\rm modes}\ge\gamma\quad\Longrightarrow\quad
 E\ge c_{k,\gamma}[\log(1/v)]^k\qquad (0<v<v_{k,\gamma}).
\]
The same conclusion holds for fixed physical smearings for the factors of Theorem~\ref{thm:sharp}. The constants depend on the list. The argument allows a reference if tube equality also holds jointly.
\end{thm}
\noindent\textit{Proof.}
Complete the free list to a finite symplectic frame with extra free test labels in \(B\). The space of smooth compact base data is nondegenerate, since independent field and momentum tests separate the two data. To extend a finite span, split off its nondegenerate pairs and choose dual partners for a basis of its radical in their symplectic orthogonal space. Nondegeneracy gives the required independent linear functionals. Use time cutoffs to represent the partners as compact tests.

Write \(Y\) for the column operator of these perturbed labels in time-zero coordinates and \(Y_0\) for the free labels. On the finite box,
\[
 \|W(Y-Y_0)\|\le Cv .
\]
Indeed the difference in advanced or retarded fields has source \(-V\) times the unperturbed field. The energy estimate controls \(H^1\oplus L^2\) of compact data, hence the weighted norm, including the infrared term. Physical tests change to \(H^3l\) in the rescaled equation. For \(\beta=0,\ m>0\), \(H-1=O(v)\) follows algebraically. For \(\beta\ne0\) use the equation for \(H-1\) in Section~\ref{sec:sharp} with \(u_M\) replaced by \(V_H\) and zero data before the fixed box. On \(|H-1|\le1\) the source is bounded by \(C(|H-1|+v)\). Spherical means and Gronwall give \(C'v\) on the slab, closing the bootstrap for small \(v\).

Smooth free labels have \(\|WQY_0\|\le C_kN^{-k}\) for every \(k\), by applying powers of the angular Laplacian. This holds also at low momentum by compact data. With \(Z=(I+T)PY\) from Section~\ref{sec:lower}, the columns lie in \(\cK(O)\) and
\[
 \|W(Z-Y)\|\le r_k:=C_k\big(N^{-k}+v e^{CN}\big).
\]

\pagepart{Fixed probes}{Why this covers sharp spectral measurements}
\noindent Small changes of labels alone do not control arbitrary bounded functions of the modes in operator norm. We use a near-identity change of canonical coordinates. Let \(\Omega_s\) represent the symplectic form on the real Hilbert space, and \(J_0=Y^*\Omega_sY\). It has a uniformly bounded inverse for small \(v\), by the free construction. For \(0\le t\le1\) put
\[
 L_t=Y+t(Z-Y),\quad B_t=J_0^{-1}L_t^*\Omega_s L_t,\qquad
 X_t=L_t B_t^{-1/2}.
\]
The power series about \(I\) applies when \(r_k\) is small. Since \(B_t^*J_0=J_0B_t\), \(X_t^*\Omega_sX_t=J_0\). Also \(X_0=Y\), \(X_1\) spans the columns of \(Z\), and \(\|WX_t\|\le C,\ \|W\dot X_t\|\le C r_k\).

Define real finite-rank operators
\[
 \Pi=X_tJ_0^{-1}X_t^*\Omega_s,\qquad A=\dot X_t J_0^{-1}X_t^*\Omega_s,
 \qquad K_t=A-A^\sharp-\Pi A\Pi .
\]
Here \(\Pi\) is the symplectic projection, \(A=A\Pi\), and differentiating the constant Gram matrix gives \(\Pi(A+A^\sharp)\Pi=0\). Thus \(K_t^\sharp=-K_t\) and \(K_t X_t=\dot X_t\). Every term factors through the finite coefficient space and \(\Omega_s\) commutes with \(W\). Hence \(\|WK_tW\|_{\Schat_2}\le C r_k\).

Solve \(\dot G_t=K_tG_t,\ G_0=I\). The flow is symplectic and \(G_1Y=X_1\). Dyson summation with \(W^{-2}\) insertions gives \(\|W(G_1-I)W\|_{\Schat_2}\le C r_k\). Taking the small logarithm preserves this bound. Conjugate \(G_1\) by \(S^{-1}\) and \(S\) to act on incoming labels. Lemma~\ref{lem:S} gives bounded \(WS^{\pm1}W^{-1}\) and \(W^{-1}S^{\pm1}W\), so the logarithm is still weighted Hilbert--Schmidt of order \(r_k\).

Lemma~\ref{lem:impl} now gives one unitary carrying the whole measured algebra into the tube. For each contraction its expectation changes by at most \(C[r_k(1+L)+\sqrt{E/L}]\) by spectral truncation. Apply this to both states and use tube equality. Take \(N=\lfloor\theta\log(1/v)\rfloor\) as before and \(L=c_\gamma/r_k\) for sufficiently small \(c_\gamma\). A gap \(\gamma\) forces \(E\ge c'_\gamma/r_k\), proving Theorem~\ref{thm:fixed}.\hfill\(\square\)
\standout{\textbf{Boundary of the result.} The theorem allows the decision rule on the selected modes to change arbitrarily. It does not impose a lower bound of this order on every measurement supported in a fixed open subregion. Such a region has infinitely many modes. Flat-null test combinations need separate treatment.}

\pagepart{Fixed probes}{Sharper tests for specified readout devices}
\begin{cor}[A fixed angular bandwidth]
Suppose the fixed list has a finite angular expansion around the laboratory centre, spatially at each time. Under the independence hypothesis of Theorem~\ref{thm:fixed}, a fixed nonzero gap on its generated von Neumann algebra requires \(E\ge c_\gamma/v\) for small \(v\). For fixed-strength controlled Weyl readouts in a fixed finite circuit, one has the stronger necessary bound \(E\ge c_\gamma/v^2\).
\end{cor}
\begin{proof}
The unperturbed equation and propagators commute with rotations. Thus each free label is already of finite angular order. Its symplectic partners can have the same angular cutoff by projecting any smooth compact base partners. Projection preserves the pairings with the original list. More explicitly, on the finite real span of the data and their images by \((q,\pi)\mapsto(-\pi,q)\), this transformation is compatible with the unweighted \(L^2\) symplectic form. The span is nondegenerate. A basis extending the list gives the desired partners, represented by tests via a time step. Choose a fixed \(N\) above all their angular orders. The error \(r_k\) in the preceding proof can be replaced by \(Cv\). The same cutoff argument yields the first assertion.

For a single incoming Weyl label \(y\) and its tube approximation \(y+e\), the proof gives \(\|We\|\le Cv\) after transport, with \(\|y\|\le C\). The Weyl phase costs \(C\|e\|\). On any vector of mean energy \(E\), including a purification,
\[
 \|(\W(e)-I)\psi\|
 \le \|(a^*(e)-a(e))\psi\|
 \le 2\|\omega^{-1/2}e\|\sqrt E+\|e\|.
\]
This follows from the spectral theorem and the annihilation bound. Thus tube agreement bounds the difference in the two Weyl expectations by \(Cv(1+\sqrt E)\). Each outgoing matrix entry in a fixed finite controlled Weyl circuit is a finite sum of such terms for combined labels and scalar phases. Fixed finite reference dimensions and circuit size permit a constant depending on the device. A fixed gap gives the second assertion.
\end{proof}
\topic{A useful example and its limit}
A radial test in a spatial shell with a smooth compact time switching function has only angular order zero. The potential may still have infinitely many angular modes. The test samples a shell surrounding the laboratory, so its support is different from a single compact station to one side. A finite spherical expansion cannot be supported in a proper angular patch unless it is zero. Theorem~\ref{thm:fixed} covers that station when finitely many fixed smooth modes are specified.
\topic{Why the distinction matters}
A finite number of specified quadratures still permits arbitrary sharp spectral projections and infinite precision in the decision rule. A finite list of fixed-strength gates is a narrower class. Neither class contains the varying family of cap modes used for the upper estimate.

\chap{Code energy}{Codes of fixed logical dimension}\label{sec:qudit}
\begin{prop}[Energy of a code on the constructed metrics]\label{prop:qudit}
For each fixed \(d\ge2\) the construction in Theorem~\ref{thm:sharp} permits an exact private \(d\)-level quantum code with mean energy bounded by \(C_d M\). Its decoder is in the diamond. Corollary~\ref{cor:cost} gives a matching logarithmic lower order for the maximally entangled test. No bound uniform in \(d\) is asserted.
\end{prop}
\noindent\textit{Proof.}
Keep the cap quadrature, the filter vector \(\Psi_0\) and its displacement. In a separate small fixed spatial ball inside the base and outside the tube take an oscillator \(Y\) on the rescaled Cauchy slice. A unit real smearing from a fixed three-dimensional smooth test space can satisfy both orthogonality conditions to \(q_M,\pi_M\). Thus \(Y\) commutes with the displacement and cap quadrature. Take a flag oscillator \(Z\) at zero time far enough away to commute with the diamond and displacement. The base contains the full support needed for the readout, while the initial displacement extends at most \(2/M\) beyond it.

For an oscillator and \(n\ge1\) use the isometries \(I_j^{(n)}|k\rangle=|nk+j\rangle\), \(0\le j<n\), on its Hermite basis. They have orthogonal ranges summing to the whole space, and the block matrix units are \(I_i^{(n)}I_j^{(n)*}\). Use \(n=d\) on \(Y\), \(n=d^2\) on \(Z\), writing the two families \(I_i,V_j\). Define \(S_0|i\rangle=I_i\Psi_0\) and label the \(d^2\) shift-phase unitaries by \(U_j\). Set
\[
 a_j=4j s_M/c_M,\qquad
 J=\frac1d\sum_{j=0}^{d^2-1} V_j D_M(a_j)S_0 U_j .
\]
The ranges of \(V_j\) kill all cross terms even with any tube observable inserted. The twirl gives \(J^*TJ=d^{-1}\tr(S_0^*T S_0)I\) for tube \(T\), proving privacy and isometry. The cap intervals for the displaced filter are disjoint. Partition the real line accordingly, assigning unused points arbitrarily. With \(P_j\) the resulting projections and \(L_Y\) the block representation, the homomorphism
\[
 X\longmapsto\sum_j P_j L_Y(U_j X U_j^*)
\]
intertwines \(J\). This variant needs no product assumption on the initial filter and the two extra oscillators. Privacy and decoding tensor with a reference.
\topic{Physical location}
The fixed second ball can be chosen as close as desired to the limiting cap point while keeping it disjoint from all sufficiently small caps. The decoder then fits in any prescribed neighbourhood of that boundary point intersected with \(B\), for large \(M\). Preparation is global as in Theorem~\ref{thm:code}.

\topic{Uniform energy control}
Lemma~\ref{lem:modes} proves finiteness at each fixed metric. For a varying family, a poorly conditioned change of oscillator basis could lose the scale. The following estimate avoids choosing a uniform symplectic completion.

Write \(c\) for the oscillator annihilator of \(Y\) or \(Z\), and \(\mathcal N_{\rm part}=\dd\Gamma(I)\) for incoming number. In the incoming space \(c\) is a linear combination of an annihilation and a creation operator. The two profiles have uniformly bounded \(\|(1+\omega)^{1/2}\cdot\|\) norms. This follows by propagating fixed-space smooth data back over a fixed time with bounded potential and compact support. The choice of smearing in a unit sphere of a fixed finite-dimensional test space is harmless. Hence
\[
 \|c^{(*)}\psi\|\le C\|(\mathcal N_{\rm part}+1)^{1/2}\psi\|.
\]
For \(I_j=I_j^{(n)}\) the Hermite identity \(I_j^*c^*c I_j=n c^*c+j\) gives the same estimate, with \(C_n\), for \(c^{(*)}I_j\psi\) and \([c^{(*)},I_j]\psi\).

At the level of smeared annihilators decompose
\[
 a(p)=u(p)c+v_1(p)c^*+a_\perp(p),\qquad
 u(p)=[a(p),c^*],\quad v_1(p)=-[a(p),c].
\]
The remainder commutes with \(c,c^*\), hence with the oscillator isometries on the finite-mode Schwartz core. Indeed complete the pair for each individual \(M\). The remainder is linear in the other modes. The isometries preserve rapidly decaying Hermite coefficients. The coefficient functions \(u,v_1\) have the same uniform weighted bounds as the two profiles. Therefore
\[
 \int (1+\omega_p)\|[a(p),I_j]\psi\|^2\,\dd^3p
 \le C_n\langle\psi,(\mathcal N_{\rm part}+1)\psi\rangle .
\]
Using \(a(p)I_j=I_j a(p)+[a(p),I_j]\) and the annihilation integral for \(\mathcal N_{\rm part}+H_0\) gives a bound for \(1+\mathcal N_{\rm part}+H_0\) after \(I_j\) by \(C_n\) times its value before. The estimate extends by form closure, or one may stay on the finite-mode Schwartz vectors used here.

The filter has bounded number expectation and energy \(O(M)\). Apply the two oscillator isometries before displacement, which commutes with both. Each branch has energy \(O_d(M)\) by the Weyl shift bound. The triangle inequality for \(H_0^{1/2}\) on the fixed finite sum preserves that order uniformly on the logical unit sphere. Every vector is a finite-mode Schwartz vector with smooth profiles for each \(M\), so Lemma~\ref{lem:modes} gives the Hadamard property. This proves Proposition~\ref{prop:qudit}.\hfill\(\square\)

\clearpage
\running{References}
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup\linespread{1}\fontsize{9.6}{11.4}\selectfont

\endgroup

\begin{thebibliography}{99}
\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}\setlength{\itemsep}{3pt plus 0.6pt minus 0.5pt}
\bibitem{Borchers} H.~J. Borchers, \"Uber die Vollst\"andigkeit lorentzinvarianter Felder in einer zeitartigen R\"ohre, \emph{Nuovo Cimento} \textbf{19} (1961), 787--793. \doi{10.1007/BF02733373}.
\bibitem{Araki} H. Araki, A generalization of Borchers' theorem, \emph{Helv. Phys. Acta} \textbf{36} (1963), 132--139.
\bibitem{SW} A. Strohmaier and E. Witten, Analytic states in quantum field theory on curved spacetimes, \emph{Ann. Henri Poincar\'e} \textbf{25} (2024), 4543--4590. \arxiv{2302.02709}.
\bibitem{SWT} A. Strohmaier and E. Witten, The timelike tube theorem in curved spacetime, \emph{Commun. Math. Phys.} \textbf{405} (2024), article 153. \arxiv{2303.16380}.
\bibitem{BGP} C. B\"ar, N. Ginoux and F. Pf\"affle, \emph{Wave Equations on Lorentzian Manifolds and Quantization}, ESI Lectures in Mathematics and Physics, European Mathematical Society, 2007. \arxiv{0806.1036}.
\bibitem{SV} H. Sahlmann and R. Verch, Microlocal spectrum condition and Hadamard form for vector-valued quantum fields in curved spacetime, \emph{Rev. Math. Phys.} \textbf{13} (2001), 1203--1246. \arxiv{math-ph/0008029}.
\bibitem{Witten} E. Witten, Algebras, regions, and observers, \arxiv{2303.02837} (2023).
\bibitem{Liao} Z. Liao, Q. L\"u, X. Zhang and Y. Zheng, Observability of wave equations with time- and space-dependent potentials, \arxiv{2610.25327v3} (2026).
\bibitem{LO} T. Liimatainen and L. Oksanen, Counterexamples to inverse problems for the wave equation, \emph{Inverse Probl. Imaging}. \doi{10.3934/ipi.2021058}. \arxiv{2101.10740}.
\bibitem{FH} \AA. Folkestad and S. Hern\'andez-Cuenca, Conformal rigidity from focusing, \emph{Class. Quantum Grav.} \textbf{38} (2021), 215005. \arxiv{2106.09037}.
\bibitem{Mosca} M. Mosca, A. Tapp and R. de Wolf, Private quantum channels and the cost of randomizing quantum information, \arxiv{quant-ph/0003101} (2000).
\bibitem{Crann} J. Crann, D.~W. Kribs, R.~H. Levene and I.~G. Todorov, Private algebras in quantum information and infinite-dimensional complementarity, \arxiv{1510.06672} (2015).
\bibitem{Folland} G.~B. Folland, \emph{Harmonic Analysis in Phase Space}, Annals of Mathematics Studies 122, Princeton University Press, 1989.
\bibitem{Dym} W. Dybalski, A sharpened nuclearity condition for massless fields, \emph{Lett. Math. Phys.} \textbf{84} (2008), 217--230. \arxiv{0803.1468}.
\bibitem{Cam} P. Camassa, Relative Haag duality for the free field in Fock representation, \emph{Ann. Henri Poincar\'e} \textbf{8} (2007), 1433--1459. \arxiv{math-ph/0607057}.
\bibitem{Split} R. Longo, V. Morinelli, F. Preta and K.-H. Rehren, Split property for free massless finite helicity fields, \arxiv{1806.04967}.
\bibitem{Choi} M.-D. Choi, Completely positive linear maps on complex matrices, \emph{Linear Algebra Appl.} \textbf{10} (1975), 285--290. \doi{10.1016/0024-3795(75)90075-0}.
\bibitem{Dyp} W. Dybalski, A sharpened nuclearity condition and the uniqueness of the vacuum in QFT, \arxiv{0706.4049} (2007).
\bibitem{EF} J.-P. Eckmann and J. Fr\"ohlich, \href{https://www.numdam.org/item/AIHPA_1974__20_2_201_0.pdf}{Unitary equivalence of local algebras in the quasifree representation}, \emph{Ann. Inst. H. Poincar\'e A} \textbf{20} (1974), 201--209.
\bibitem{St} A. Strohmaier, On the local structure of the Klein--Gordon field on curved spacetimes, \arxiv{math-ph/0008043} (2001).
\bibitem{Probe} E. Tjoa and K. Gallock-Yoshimura, Channel capacity of relativistic quantum communication with rapid interaction, \emph{Phys. Rev. D} \textbf{105} (2022), 085011. \arxiv{2202.12301}.
\bibitem{FR} K. Fredenhagen and K. Rejzner, Perturbative algebraic quantum field theory, \arxiv{1208.1428}.
\bibitem{HW} S. Hollands and R.~M. Wald, Local Wick polynomials and time ordered products of quantum fields in curved spacetime, \arxiv{gr-qc/0103074}.
\bibitem{HWR} S. Hollands and R.~M. Wald, On the renormalization group in curved spacetime, \arxiv{gr-qc/0209029}.

\bibitem{Der} J. Derezi\'nski, Bosonic quadratic Hamiltonians, \arxiv{1608.03289}.

\end{thebibliography}
\end{document}